\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{upquote}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\loss}{loss}
\DeclareMathOperator{\lost}{lost}
\DeclareMathOperator{\lens}{lens}
\DeclareMathOperator{\segm}{seg}
\DeclareMathOperator{\sg}{sg}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Leg}{Leg}
\DeclareMathOperator{\env}{env}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\EE}{\mathbb E}
\newcommand{\II}{\mathbb I}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cU}{\mathcal U}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\cO}{\mathcal O}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fu}{\mathfrak u}
\newcommand{\fv}{\mathfrak v}
\newcommand{\nn}{\mathbf n}
\newcommand{\bx}{\mathbf x}
\newcommand{\bu}{\mathbf u}
\newcommand{\Loss}{\mathsf L}
\newcommand{\tw}{\mathsf w}
\newcommand{\cosf}{\mathsf c}
\newcommand{\nsub}{n_{\mathrm{sub}}}
\newcommand{\nband}{n_{\mathrm{b}}}
\newcommand{\ra}{r_{\mathrm a}}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\hal}{\widehat\alpha}
\newcommand{\hbe}{\widehat\beta}
\newcommand{\hA}{\widehat{\mathcal A}}
\newcommand{\hW}{\widehat W}
\newcommand{\epre}{\varepsilon_\tau^{\mathrm{pre}}}
\newcommand{\elin}{\varepsilon_{\mathrm{lin}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,\,#2\rangle}

\title{Any seventeen points in the plane can be covered\\ by pairwise disjoint open unit disks}
\author{Xingyang Li\thanks{Massachusetts Institute of Technology.} \and Kunpeng Wang\thanks{Massachusetts Institute of Technology.}}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\sigma$ be the largest integer $n$ such that every set of $n$ points in the
Euclidean plane can be covered by pairwise disjoint open unit disks. We give
computer-assisted proofs that $\sigma\ge16$ and that $\sigma\ge17$. In both
proofs the disks are first centered on a random isometric copy of the triangular
lattice, and when a point is missed the packing is deformed along explicit
velocity fields until that point is reached. For sixteen points only pair
distances are needed. A quadratic inequality for the translation-invariant
operator $\cL=I-\cP+2\cQ$, combined with $80$ monotone velocity fields, reduces
the theorem to the negativity of a function $\cD+\cR$ of one distance, and we
verify $\cD+\cR<-3/64$ on $[0,60]$. For seventeen points we first confine all
pair distances of a counterexample to $[0.0025,29.4]$. We then prove an
inequality for the numbers of missed and lost points in which every joint motion
coefficient is nonpositive. This reduces the theorem to the negativity of a
function of the three side lengths of a triangle, which is verified by
outward-rounded interval arithmetic in $160{,}437{,}660$ box checks with no
failure. The theorem for sixteen points is also proved in Lean~4 without
numerical hypotheses and without an external verifier program. The soundness of
the numerical checker used there is proved from the three standard axioms, and a
single \texttt{native\_decide} evaluates it over $3{,}200$ intervals, so this
proof trusts the Lean compiler and runtime in addition to the kernel. The
reduction for seventeen points is formalized in Lean~4 conditionally on seven
numerical hypotheses, which are verified outside Lean. Together with the
$38$-point obstruction of Malkemus, our result gives $17\le\sigma\le37$.
\end{abstract}

\section{Introduction}

\subsection{The problem and the main results}

Which finite point sets in the plane can be covered by pairwise disjoint unit
disks? All disks in this paper are open and have radius one unless another
radius is stated. A point is therefore covered by a disk when its distance from
the center is strictly less than one, and two disks are disjoint exactly when
their centers are at distance at least two. Following the convention of Bundo and
Nakai~\cite{BundoNakai}, let $\sigma$ denote the largest integer $n$ such that
every set of $n$ points in $\RR^2$ can be covered by pairwise disjoint open unit
disks.

\begin{mainthm}\label{thm:sixteen}
Every set of at most sixteen points in the Euclidean plane can be covered by a
finite collection of pairwise disjoint open unit disks. Consequently
$\sigma\ge16$.
\end{mainthm}

\begin{mainthm}\label{thm:main}
Every set of at most seventeen points in the Euclidean plane can be covered by a
finite collection of pairwise disjoint open unit disks. Consequently
$\sigma\ge17$.
\end{mainthm}

\begin{remark}\label{rem:upper}
Malkemus~\cite{Malkemus} gives a set of $38$ points that cannot be covered, so
that $\sigma\le37$. Combined with Theorem~\ref{thm:main} this yields
\[
  17\le\sigma\le37 .
\]
The upper bound is not used in any of our proofs.
\end{remark}

Theorem~\ref{thm:sixteen} is not only a special case of Theorem~\ref{thm:main}.
It is used in the proof of the latter, and it has a simpler proof that involves
the points only through their pair distances. It also has a proof in Lean~4
without numerical hypotheses, in which one finite evaluation relies on the Lean
compiler (Subsection~\ref{subsec:lean}).

Both theorems are computer-assisted. Each proof uses a \emph{certificate}, that
is, a finite list of explicit numbers that fixes all coefficients, weights and
velocities, and a \emph{verifier}, that is, a program that checks the required
inequalities for this certificate. The verifiers use interval arithmetic with
outward rounding and are described in Sections~\ref{sec:enclosures}
and~\ref{sec:verification}.

\subsection{History}

The question goes back to a puzzle posed by Inaba in 2008~\cite{Inaba}. An
averaging argument, for which we refer to~\cite{Aloupis}, settles ten points.
Place unit disks at the points of a triangular lattice of minimum distance two
and choose the position of the lattice at random. A given point is missed with
probability
\[
  q=1-\frac{\pi}{2\sqrt3}=0.0931\ldots .
\]
Since $10q<1$, some position misses none of ten given points. Since $11q>1$, the
argument says nothing about eleven. Aloupis, Hearn, Iwasawa and
Uehara~\cite{Aloupis} proved that any twelve points can be covered. In the other
direction, explicit configurations that cannot be covered give upper bounds for
$\sigma$. Elser~\cite{Elser} constructed such a configuration with $55$ points,
and Okayama, Kiyomi and Uehara~\cite{Okayama} constructed one with $53$ points.
In~\cite{Aloupis} the bound was lowered to $49$ by an analytic construction and
to $44$ by a computer search. The results relevant to this paper are collected in
Table~\ref{tab:history}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Source & Year & Bound\\
\midrule
Inaba~\cite{Inaba}, see~\cite{Aloupis} & 2008 & $\sigma\ge10$\\
Elser~\cite{Elser} & 2011 & $\sigma\le54$ ($55$-point construction)\\
Okayama, Kiyomi, Uehara~\cite{Okayama} & 2011 & $\sigma\le52$ ($53$-point construction)\\
Aloupis, Hearn, Iwasawa, Uehara~\cite{Aloupis} & 2012 & $\sigma\ge12$; $\sigma\le49$ (analytic)\\
 & & $\sigma\le44$ (computer search)\\
Bundo, Nakai~\cite{BundoNakai} & 2026 & $12\le\sigma\le42$\\
Perrault~\cite{Perrault} & 2026 & any $12$ points, closed disks\\
Chen~\cite{Chen} & 2026 & $\sigma\ge13$\\
Malkemus~\cite{Malkemus} & 2026 & $14\le\sigma\le37$ ($38$-point obstruction)\\
This paper, Theorem~\ref{thm:sixteen} & 2026 & $\sigma\ge16$ (function of one distance)\\
This paper, Theorem~\ref{thm:main} & 2026 & $\sigma\ge17$ (function of three distances)\\
\bottomrule
\end{tabular}
\caption{Bounds for covering points by disjoint unit disks.}
\label{tab:history}
\end{table}

\subsection{Sixteen points: one distance}

Suppose that sixteen points cannot be covered. We may assume that their diameter
is at most $60$ (Lemma~\ref{lem:diameter}). Rotate and translate the points at
random relative to the triangular lattice, and let $M$ be the number of points
that are missed. Then $M\ge1$ always, while the mean of $M$ is
$\mu=16q=1.489\ldots$. Hence $M=1$ with probability at least
$2-\mu=0.5103\ldots$, so configurations with a single missed point are common.
The proof plays two estimates against each other.

The first estimate is geometric. If a single point is missed, we move the disk
centers linearly in time so that the packing condition is preserved and the disk
nearest to the missed point approaches it. At the moment of contact some
previously covered point must have been lost, since otherwise a slightly later
time would give a cover. The probability that a given partner is lost depends
only on its distance from the missed point. This bounds a weighted frequency of
single misses by the average of an explicit function $\cD$ over the pair
distances.

The second estimate is analytic. We introduce two functions of the random
position, $Y$ and $Z$, satisfying $0\le Y\le Z$ almost everywhere. The function
$Y$ is a weighted count of excess misses. The upper bound $Y\le Z$ expresses the
fact that at most thirteen points are missed at almost every translation, which
follows by comparing four half-period translations of the lattice
(Lemma~\ref{lem:thirteen}). For averages $\cP$ and $\cQ$ over translations with
nonnegative weights, both $\ip{Y}{\cP Y}$ and $\ip{Y}{\cQ(Z-Y)}$ are nonnegative.
Adding these terms to a quadratic expression in $Y$ and completing the square
with respect to
\[
  \cL=I-\cP+2\cQ
\]
gives an inequality whose terms are all Fourier series on the torus
(Proposition~\ref{prop:square}). The presence of $\cQ$ is what permits the total
mass of $\cP$ to exceed one. In our certificate this mass is $2.793\ldots$, while
the multipliers of $\cL$ remain positive. After averaging over rotations, the
inequality involves the points only through their pair distances and is expressed
by a second radial function $\cR$.

Combining the two estimates, a counterexample would satisfy
$0\le\Av[\cD+\cR]$, where $\Av$ is the average over the $240$ ordered pairs of
distinct indices. The theorem follows once $\cD+\cR$ is negative on $[0,60]$.
This last step resembles the linear programming method of Cohn and
Elkies~\cite{CohnElkies}: positive-definite functions of the pair distance are
combined so that a sign condition on one radial variable yields the result.

\subsection{Seventeen points: triangles}\label{subsec:overview17}

For seventeen points the mean number of misses is $17q=1.582\ldots$, and the
guaranteed probability of a single miss drops from $0.5103\ldots$ to
$0.4172\ldots$. The comparison of four half-period translations now gives only
$M\le14$. More importantly, the one-distance argument charges a repair by the
expected number of lost partners. Since only one lost partner is needed to block
a repair, poses in which several partners are lost at once are overcharged, and a
function of one distance cannot record this. Our proof for seventeen points
recovers part of the excess by means of functions of three points. We do not
claim that a proof using only pair distances is impossible.

The passage to triangles creates a numerical difficulty. An inequality for
triples has a three-dimensional parameter domain. If it contains joint motion
terms of both signs, then an interval enclosure must control the difference of
two large and strongly correlated quantities on every box. Interval arithmetic
treats the two quantities as if they varied independently and overestimates their
difference. This is the dependency problem of interval arithmetic, and here it
would force a very fine subdivision. We avoid it by a sign condition. In the
inequality of Section~\ref{sec:triangle} the coefficients satisfy
\[
  A_e\ge0,\qquad B_e\le0,\qquad C_e\le0,
\]
where $A_e$ multiplies the number of points lost under the velocity field $e$ and
$B_e,C_e$ multiply the joint terms. Positive motion terms therefore depend on one
distance only. Every joint motion term can be bounded above by zero, and a
sharper bound is an improvement that may be used or ignored. We call this the
\emph{sign-definite} condition on the joint motion terms. The remaining triple
term, the probability that three given points are missed simultaneously, does not
depend on the motion.

The proof of Theorem~\ref{thm:main} has three parts. In
Section~\ref{sec:reductions} we exclude counterexamples with a pair at distance
at most $1/400$, by a version of the sixteen-point argument with one marked
point, and counterexamples of diameter at least $29.4$, by projecting to a line.
In Section~\ref{sec:triangle} we derive a function $\cF$ of the side lengths of a
triangle whose average over the $4080$ ordered triples of a counterexample is
nonnegative. It combines the counting inequality, two operators of the type
used for sixteen points, squares of angular sums at each point, and averaged
placements of two points. In Section~\ref{sec:verification} we verify that $\cF$
is negative for all triangles with sides in $[0.0025,29.4]$.

Sections~\ref{sec:inequality}--\ref{sec:enclosures} contain the proof of
Theorem~\ref{thm:sixteen}. The principal notation is listed in
Tables~\ref{tab:notation} and~\ref{tab:notation17}. Section~\ref{sec:workflow}
describes how the work was carried out.

\begin{table}[p]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$\Lambda$, $\TT$, $\Lambda^*$ & triangular lattice, torus $\RR^2/\Lambda$, dual lattice of wave vectors & \ref{sec:inequality}, \ref{sec:operators}\\
$a_i$, $d_{ii'}$ & sites and their mutual distances & \ref{sec:inequality}\\
$\theta,\xi$, $p_i=O_\theta a_i+\xi$ & rotation, translation, position of site $i$ & \ref{sec:inequality}\\
$\chi$, $q$, $\mu$, $m$ & miss indicator, $\int\chi$, $16q$, $\mu-1$ & \ref{sec:inequality}\\
$M,N,S$ & number of misses, $M-1$, $\one_{\{M=1\}}$ & \ref{sec:inequality}\\
$\Sigma_f$ & linear statistic $\sum_i f(p_i)$ & \ref{sec:inequality}\\
$g,\zeta,b$ & functions and constant of an operator certificate & \ref{sec:inequality}\\
$\eta$, $\omega$ & $\chi-\zeta$, singleton weight $\eta(\eta+2(b-g))$ & \ref{sec:inequality}\\
$X,Y,Z$ & excess observables (functions of the pose) & \ref{sec:inequality}\\
$G,F,\Gamma$ & $\Sigma_g-b$, nonnegative observable, $G+X+F+\cQ Z$ & \ref{sec:inequality}\\
$\cP,\cQ,\cL$ & averaging operators, $\cL=I-\cP+2\cQ$ & \ref{sec:inequality}\\
$\hal_k,\hbe_k,\ell_k$ & Fourier multipliers of $\cP,\cQ,\cL$ & \ref{sec:inequality}\\
$h(y),w(y),s$ & coordinates of the miss sector & \ref{sec:operators}\\
$\fm$ & measure on the miss sector, of mass $q$ & \ref{sec:operators}\\
$\xi_j$, $\cA_j$, $\hA_j(k)$ & the $325$ shifts, their smoothed averages, multipliers & \ref{sec:operators}\\
$\gamma_j,\alpha_j,\beta_j$ & coefficients of $F,\cP,\cQ$ & \ref{sec:operators}\\
$\chi_\circ$ & indicator of distance less than $1/12$ from $\Lambda$ & \ref{sec:operators}\\
$n_1,n_2$ & integer indices of a wave vector $k$ & \ref{sec:operators}\\
$W$, $\hW_n$, $\Phi_k$ & smoothing density, its coefficients, smoothing multiplier & \ref{sec:operators}\\
$\nband=76$ & band limit of the smoothing & \ref{sec:operators}\\
$\Av$ & average over ordered pairs of sixteen sites & \ref{sec:operators}\\
$\Psi$, $\kappa$, $\psi_\kappa$ & plane wave function, its frequencies and weights & \ref{sec:operators}\\
$f^*_k$, $c_k$ & reduced Fourier coefficients, coefficients of $\cR$ & \ref{sec:operators}\\
$\cR(d)$, $\cD(d)$ & the two radial functions & \ref{sec:operators}, \ref{sec:motions}\\
$\lambda$, $z_\lambda$, $v_\lambda$ & index, center and velocity of a disk & \ref{sec:motions}\\
$u^+_\lambda,u^-_\lambda$ & projections of $v_\lambda$ & \ref{sec:motions}\\
$e$, $\rho_e(p)$, $\tau_e(p)$ & velocity field, its probability, contact time & \ref{sec:motions}\\
$\lost_e(p,\bx)$, $\loss_e(p,d)$ & indicator of a lost partner, its mean over directions & \ref{sec:motions}\\
$K=176$, $\cE$ & spectral cutoff (radius $K\pi$), tail energy & \ref{sec:enclosures}\\
$\env(x)$, $\cU(x)$, $T_n(x)$ & Bessel envelope, bound for $\abs{J_0''}$, expansion terms & \ref{sec:enclosures}\\
$\cosf(r,d)$ & cosine of an arc half-width & \ref{sec:enclosures}\\
$\nn$, $V$ & unit vector at contact, normal speed $\nn\cdot v_0$ & \ref{sec:enclosures}\\
$\varepsilon_p,\varepsilon_\tau,\varepsilon_\lambda$ & box error radii: position, contact time, offset & \ref{sec:enclosures}\\
$\varepsilon_r$, $\varepsilon_\phi$ & remainder in the length of an offset, error of a relative phase & \ref{sec:enclosures}\\
$H^+_n,H^-_n,\phi_n$ & corner bounds for half-widths, corner values of a relative phase & \ref{sec:enclosures}\\
$\nsub$ & spatial resolution of a subcell & \ref{sec:enclosures}\\
\bottomrule
\end{tabular}
\caption{Principal notation, Sections~\ref{sec:inequality}--\ref{sec:enclosures}.
The imaginary unit $\ii$ and the base $\ee$ of the exponential are upright.}
\label{tab:notation}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$R=799/800$, $\chi_R$ & threshold at a marked site, its miss indicator & \ref{sec:reductions}\\
$\xi'_j$, $\tw_j$, $\abs\tw$ & translations of the miss cap, their weights, sum of the weights & \ref{sec:reductions}\\
$\Delta\chi_k,\Delta X_k,\Delta\Gamma_k,\Delta c_k$, $\Delta_R$ & increments caused by a marked site, total constant increment & \ref{sec:reductions}\\
$\cD_{\mathrm{mix}},\cR_{\mathrm{mix}}$ & radial functions for pairs containing the marked site & \ref{sec:reductions}\\
$x_i$, $y_i$ & projected coordinates, $x_i-2i$ & \ref{sec:reductions}\\
$\segm(u)$ & normalized area of a circular segment & \ref{sec:reductions}\\
$\mu_{17}$ & $17q$ & \ref{sec:triangle}\\
$\Loss_e$ & number of partners lost under the field $e$ & \ref{sec:triangle}\\
$\iota$, $\Theta_\iota$, $\Omega_\iota$ & index of a list, its weight, normalization of $\omega_\iota$ & \ref{sec:triangle}\\
$\omega_*$ & combined singleton weight & \ref{sec:triangle}\\
$A_e,B_e,C_e$ & motion coefficients, constant on cells & \ref{sec:triangle}\\
$\Upsilon$ & motion functional & \ref{sec:triangle}\\
$\fc_0,\dots,\fc_3$, $\fu(d),\fv(d)$ & count constants and pair corrections & \ref{sec:triangle}\\
$\Av_2,\Av_3$ & averages over $272$ ordered pairs, $4080$ ordered triples & \ref{sec:triangle}\\
$\II[\,\cdot\,]$ & integral over roots and mean over partner directions & \ref{sec:triangle}\\
$\cO,\cY,\cH_2$ & functions of one distance ($\cY$ is unrelated to $Y$) & \ref{sec:triangle}\\
$\cH_3,\cJ,\cF_0,\cF$ & functions of a triangle & \ref{sec:triangle}\\
$d_1,d_2,d_3$; $\vartheta(d_1,d_2;d_3)$ & side lengths; angle opposite $d_3$ & \ref{sec:triangle}\\
$\varrho$ & weight of a star or an anchor & \ref{sec:triangle}\\
$P_1,P_2$, $\bu$ & anchor points, unit vector along $P_2-P_1$ & \ref{sec:triangle}\\
$\ra$, $\widetilde\chi$ & anchor radius, smoothed miss indicator & \ref{sec:triangle}\\
$\varsigma_1,\dots,\varsigma_4$ & normalized tile coordinates and distance deviations & \ref{sec:verification}\\
$\sg(x)$ & sign attached to an endpoint $x$ of a span & \ref{sec:verification}\\
\bottomrule
\end{tabular}
\caption{Additional notation, Sections~\ref{sec:reductions}--\ref{sec:verification}.}
\label{tab:notation17}
\end{table}

\section{An inequality for the missed sites}\label{sec:inequality}

\subsection{Reduction to bounded diameter}

\begin{lemma}\label{lem:diameter}
If Theorem~\ref{thm:sixteen} is false, then there is a counterexample with at most
sixteen points and diameter at most $60$.
\end{lemma}

\begin{proof}
Choose a counterexample of smallest cardinality and join two of its points when
their distance is at most four. Suppose that this graph is disconnected. By
minimality each component has a cover, from which we discard the disks that
contain no point of that component. Every remaining center is at distance less
than one from a point of its component. Points in different components are more
than four apart, so centers belonging to different components are more than two
apart. The union of the covers is then a cover of the whole set, a
contradiction. The graph is therefore connected. A path in a spanning tree has
at most fifteen edges, each of length at most four, and the diameter is at most
$60$.
\end{proof}

Until the end of Section~\ref{sec:enclosures} we fix such a counterexample.
Repeating a point if necessary, we list it as $a_1,\dots,a_{16}$ and call the
$a_i$ \emph{sites}. Put $d_{ii'}=\abs{a_i-a_{i'}}\in[0,60]$.

\subsection{Random poses}

Let
\[
  \Lambda=\ZZ\,(2,0)+\ZZ\,(1,\sqrt3).
\]
This is a triangular lattice with minimum distance two and covolume $2\sqrt3$.
Write $\TT=\RR^2/\Lambda$, equipped with its uniform probability measure, and let
$\int$ denote integration over $\TT$ with respect to this measure. A \emph{pose}
is a pair $(\theta,\xi)$ consisting of a uniform rotation angle $\theta$ and an
independent uniform point $\xi\in\TT$. The corresponding site positions are
\[
  p_i=O_\theta a_i+\xi\in\TT,
\]
where $O_\theta$ is the rotation by $\theta$. We write $\EE$ for the expectation
over poses and $\EE_\theta$ for the average over the rotation alone.

Let $\chi:\TT\to\{0,1\}$ be the miss indicator, equal to one at distance at least
one from $\Lambda$ and zero elsewhere. Define
\[
  q=\int\chi=1-\frac{\pi}{2\sqrt3},\qquad \mu=16q,\qquad m=\mu-1,
\]
\[
  M=\sum_{i=1}^{16}\chi(p_i),\qquad N=M-1,\qquad S=\one_{\{M=1\}}.
\]
If $M=0$ for some pose, then every site lies in an open unit disk centered at a
point of the lattice in that pose. Applying the inverse isometry and removing
unused disks would give a cover. Therefore
\begin{equation}\label{eq:Mgeone}
  M\ge1\quad\text{for every pose},
\end{equation}
so that $N\ge0$, and $\EE N=m$.

\begin{lemma}\label{lem:thirteen}
For every rotation $\theta$, the inequality $M\le13$ holds for almost every
translation $\xi$.
\end{lemma}

\begin{proof}
Tile the plane by the triangles of side two with vertices in $\Lambda$, and
divide each into four triangles of side one. By convexity each of the three
corner triangles lies in the closed unit disk about the corresponding vertex.
Outside a null set, a missed point therefore lies in a central triangle.

On $\TT$ the finer tiling has eight triangles, four of each orientation, and
exactly one triangle of each orientation is central. The four translations by
$(\tfrac12\Lambda)/\Lambda$ permute the four triangles of a given orientation
transitively, since they carry their vertices through the four half-period
classes. Hence, outside the union of finitely many null sets, each site is
missed in at most one of the four poses obtained from $(\theta,\xi)$ by these
translations. The four miss counts add up to at most sixteen. Each of them is at
least one by~\eqref{eq:Mgeone}, so none exceeds thirteen (see
Figure~\ref{fig:translations}).
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_translations.pdf}
\caption{Geometric proof of Lemma~\ref{lem:thirteen}. (a)~In any side-$2$
triangle of $\Lambda$, the three corner triangles of side~$1$ lie inside the
unit disks centered at the vertices, confining every uncovered point to the
central triangle. (b)~On the fundamental torus~$\TT$, the four half-period
shifts in $(\tfrac12\Lambda)/\Lambda$ permute the four side-$1$ triangles of
each orientation transitively, so each site is missed in at most one of the four
translated poses.}
\label{fig:translations}
\end{figure}

\subsection{Excess observables}

For a bounded function $f$ on $\TT$ put $\Sigma_f=\sum_{i=1}^{16}f(p_i)$. Let
$g$ and $\zeta$ be bounded measurable real functions on $\TT$ that vanish where
$\chi=0$, with $0\le\zeta\le\chi$, and let $b$ be a real constant. Set
\begin{equation}\label{eq:omega}
  \eta=\chi-\zeta,\qquad \omega=\eta\bigl(\eta+2(b-g)\bigr),
\end{equation}
and define the observables
\begin{equation}\label{eq:XYZ}
  X=M-2+\Sigma_\zeta,\qquad
  Y=X+S\,\Sigma_\eta,\qquad
  Z=X+1-\frac{N}{12},\qquad
  G=\Sigma_g-b .
\end{equation}

\begin{lemma}\label{lem:YZ}
For every rotation, $0\le Y\le Z$ for almost every translation.
\end{lemma}

\begin{proof}
Suppose first that $M=1$ and that site $i$ is the one missed. Then
$X=-1+\zeta(p_i)$ and $\Sigma_\eta=1-\zeta(p_i)$, so $Y=0$. Since $N=0$, we also
have $Z-Y=1-\Sigma_\eta=\zeta(p_i)\ge0$. If $2\le M\le13$, then
$Y=X=M-2+\Sigma_\zeta\ge0$ and $Z-Y=1-N/12=(13-M)/12\ge0$. By
\eqref{eq:Mgeone} and Lemma~\ref{lem:thirteen} these cases exhaust almost all
translations.
\end{proof}

\begin{lemma}\label{lem:identity}
For every pose,
\[
  Y^2-2Y(G+X)=S\,\Sigma_\omega-X^2-2XG .
\]
\end{lemma}

\begin{proof}
Since $S^2=S$, substituting $Y=X+S\Sigma_\eta$ and expanding gives
\[
  Y^2-2Y(G+X)=S\bigl(\Sigma_\eta^2-2\Sigma_\eta G\bigr)-X^2-2XG .
\]
When $S=1$, only the missed site $i$ contributes to $\Sigma_\eta$ and
$\Sigma_g$. The expression in parentheses is then
$\eta(p_i)^2-2\eta(p_i)(g(p_i)-b)=\omega(p_i)$, which equals $\Sigma_\omega$
because $\omega$ vanishes where $\chi=0$.
\end{proof}

\subsection{Completing the square}

Let $\cP$ and $\cQ$ be averages over translations of $\TT$ with respect to
finite, symmetric, nonnegative measures. They act on functions of $\xi$ at a
fixed rotation. Let $\hal_k$ and $\hbe_k$ be their real Fourier multipliers at
the wave vector $k$. We assume that the operator
\begin{equation}\label{eq:L}
  \cL=I-\cP+2\cQ,\qquad \ell_k=1-\hal_k+2\hbe_k,
\end{equation}
satisfies $\ell_k>0$ for every $k$, including $k=0$, and that $\ell_k=1$ for all
but finitely many $k$. Then $\cL$ is positive and has a bounded inverse.

\begin{proposition}\label{prop:square}
Let $F$ be a bounded nonnegative function of the pose, and put
\[
  \Gamma=G+X+F+\cQ Z .
\]
Then
\begin{equation}\label{eq:square}
  0\le \EE\bigl[S\,\Sigma_\omega\bigr]-\EE\bigl[X^2+2XG\bigr]
     +\EE_\theta\sum_k\frac{\abs{\widehat\Gamma(k)}^2}{\ell_k},
\end{equation}
where $\widehat\Gamma(k)$ is the Fourier coefficient in $\xi$ at the rotation
$\theta$.
\end{proposition}

\begin{proof}
Fix $\theta$ and let $\ip{\cdot}{\cdot}$ be the inner product of square
integrable functions on $\TT$ with respect to the uniform probability measure.
By Lemma~\ref{lem:identity} and the definition of $\Gamma$,
\[
  \int\bigl(S\,\Sigma_\omega-X^2-2XG\bigr)
  =\ip YY-2\ip Y\Gamma+2\ip YF+2\ip Y{\cQ Z}.
\]
Substituting $\ip YY=\ip Y{\cL Y}+\ip Y{\cP Y}-2\ip Y{\cQ Y}$ and completing the
square, we obtain
\begin{equation}\label{eq:expansion}
\begin{split}
  \int\bigl(S\,\Sigma_\omega-X^2-2XG\bigr)+\ip\Gamma{\cL^{-1}\Gamma}
  ={}&\ip{Y-\cL^{-1}\Gamma}{\cL(Y-\cL^{-1}\Gamma)}\\
  &+2\ip YF+\ip Y{\cP Y}+2\ip Y{\cQ(Z-Y)} .
\end{split}
\end{equation}
The first term on the right is a sum of squares with weights $\ell_k>0$. The
other three are nonnegative because $Y$, $F$ and $Z-Y$ are nonnegative almost
everywhere and the measures defining $\cP$ and $\cQ$ are nonnegative. Here
translation invariance and Fubini's theorem transfer the almost-everywhere
bounds of Lemma~\ref{lem:YZ} to translates. By Parseval's identity
$\ip\Gamma{\cL^{-1}\Gamma}=\sum_k\abs{\widehat\Gamma(k)}^2/\ell_k$, and averaging
over $\theta$ gives \eqref{eq:square}.
\end{proof}

The total mass of $\cP$ is not required to be at most one. It suffices that the
combined multipliers $\ell_k$ are positive.

\section{The averaging operators and the radial function}\label{sec:operators}

\subsection{The miss sector}\label{subsec:sector}

To describe $g$ and $\zeta$ it is convenient to interchange the two Cartesian
axes, so that the lattice points become $(\sqrt3\lambda_1,\lambda_2)$ with
$\lambda_1\equiv\lambda_2\pmod2$. We refer to these as \emph{cell coordinates},
and to the axes of Section~\ref{sec:inequality} as \emph{lattice coordinates}. A
missed point is translated so that its nearest lattice point is the origin and
is then folded by the twelve symmetries of the lattice fixing the origin. Up to
null boundaries this yields a unique point of the \emph{miss sector}
\begin{equation}\label{eq:sector}
  p=\bigl(h(y)+s\,w(y),\,y\bigr),\qquad 0\le y\le\tfrac12,\quad 0\le s\le1,
\end{equation}
\[
  h(y)=\sqrt{1-y^2},\qquad w(y)=\frac{2-y}{\sqrt3}-h(y).
\]
Indeed, between the horizontal ray and the ray at $30$ degrees the Voronoi cell
of the origin is bounded by the line $\sqrt3\,p_x+p_y=2$, and
$p_x\ge h(y)\ge\sqrt3\,y$ in the stated range. The twelve copies of the sector
carry the measure
\begin{equation}\label{eq:measure}
  \dd\fm=\sqrt3\,w(y)\dd(2y)\dd s ,
\end{equation}
which is not normalized and has total mass $q$.

Divide the square of parameters $(2y,s)\in[0,1]^2$ into $16\times16$ equal
squares, ordered by the first index and then by the second. The functions $g$ and
$\zeta$ are constant on each of the resulting $256$ \emph{cells}, vanish off the
miss region, and are invariant under the lattice symmetries. The values on cell
boundaries are irrelevant.

\subsection{The certificate data}\label{subsec:data}

The analytic part of the certificate consists of the constant $b$, coefficients
$\gamma_0,\dots,\gamma_{648}$, the $256$ values of $g$, the $256$ values of
$\zeta$, weights $\alpha_0,\dots,\alpha_{324}$ and $\beta_0,\dots,\beta_{324}$,
and finitely many frequencies $\kappa>0$ with weights $\psi_\kappa$. The
frequencies are integer multiples of $1/20$, and all other numbers are integer
multiples of $10^{-9}$. The verifier checks that
\begin{equation}\label{eq:inputchecks}
  \abs g\le2,\qquad 0\le\zeta\le1,\qquad 0<\omega\le8
\end{equation}
on every cell, and that all $\gamma_j$, $\alpha_j$, $\beta_j$ and $\psi_\kappa$
are nonnegative.

\subsection{Translations and the operators
\texorpdfstring{$\cP$ and $\cQ$}{P and Q}}

In lattice coordinates consider the $325$ shifts
\[
  \xi_j=\Bigl(\frac{j_1}{24},\frac{j_2}{24\sqrt3}\Bigr),
  \qquad 0\le j_2\le j_1\le24,
\]
ordered by increasing $j_1$ and then $j_2$, with $j$ running from $0$ to $324$.
Let $\cA_j$ be the operator that averages over the twelve images of $\xi_j$
under rotations and reflections of the lattice, counted with multiplicity, and
then applies the smoothing convolution of
Subsection~\ref{subsec:smoothing}. Each $\cA_j$ is an average with respect to a
symmetric probability measure on $\TT$. Set
\begin{equation}\label{eq:PQ}
  \cP=\sum_{j=0}^{324}\alpha_j\cA_j,\qquad
  \cQ=\sum_{j=0}^{324}\beta_j\cA_j .
\end{equation}

Let $\chi_\circ=\one_{\{\dist(\cdot,\Lambda)<1/12\}}$, so that
$\Sigma_{\chi_\circ}$ counts the sites very close to a lattice point, and define
\begin{equation}\label{eq:F}
  F=\sum_{j=1}^{324}\gamma_{j-1}\,\cA_jN
   +\sum_{j=0}^{324}\gamma_{324+j}\,\cA_j\Sigma_{\chi_\circ}.
\end{equation}
For a counterexample $N\ge0$, and hence $F\ge0$. We write a bar for the mean over
$\TT$ of a function on the torus and for the mean over $\xi$ of a pose function.
The latter means do not depend on the rotation, and
\begin{equation}\label{eq:means}
\begin{gathered}
  \bar F=m\sum_{j=1}^{324}\gamma_{j-1}
    +\frac{16\pi}{144\cdot2\sqrt3}\sum_{j=0}^{324}\gamma_{324+j},\\
  \bar G=16\bar g-b,\qquad \bar X=\mu-2+16\bar\zeta,\qquad
  \bar Z=\bar X+1-\frac m{12},\\
  \bar\Gamma=\bar G+\bar X+\bar F+\hbe_0\bar Z,\qquad
  \hal_0=\sum_{j=0}^{324}\alpha_j,\qquad \hbe_0=\sum_{j=0}^{324}\beta_j .
\end{gathered}
\end{equation}

\subsection{A finite smoothing convolution}\label{subsec:smoothing}

Pairing with the lattice vectors $(2,0)$ and $(1,\sqrt3)$ shows that the
characters of $\TT$ have wave vectors
\begin{equation}\label{eq:wavevector}
  k=\pi\Bigl(n_1,\frac{2n_2-n_1}{\sqrt3}\Bigr),\quad n_1,n_2\in\ZZ,
  \qquad \abs k=2\pi\sqrt{\frac{n_1^2-n_1n_2+n_2^2}{3}} .
\end{equation}
The integers $n_1,n_2$ are the \emph{indices} of $k$. Denote the set of these
vectors by $\Lambda^*$. Let $\nband=76$. In each of the two angle coordinates
given by the characters with indices $(1,0)$ and $(0,1)$, take the density
\begin{equation}\label{eq:density}
  W(\phi)=\frac2{\nband}\,\Bigl|\sum_{n=1}^{\nband-1}
  \sin\Bigl(\frac{\pi n}{\nband}\Bigr)\ee^{\ii n\phi}\Bigr|^2
  \quad\text{relative to }\frac{\dd\phi}{2\pi}.
\end{equation}
The smoothing measure is the product of the two densities, averaged over the
twelve lattice symmetries. It is nonnegative, and it has mass one because
$\sum_{n=1}^{\nband-1}\sin^2(\pi n/\nband)=\nband/2$.

\begin{lemma}\label{lem:smoothing}
The Fourier coefficients of $W$ are
\[
  \hW_n=\frac{(\nband-\abs n)\cos(\pi\abs n/\nband)
     +\sin(\pi\abs n/\nband)\cot(\pi/\nband)}{\nband}\quad(\abs n<\nband),
  \qquad \hW_n=0\quad(\abs n\ge \nband).
\]
The multiplier of the smoothing convolution at the wave vector with indices
$(n_1,n_2)$ is
\begin{equation}\label{eq:Phi}
  \Phi_k=\tfrac13\bigl(\hW_{n_1}\hW_{n_2}
     +\hW_{n_1}\hW_{n_1-n_2}+\hW_{n_2}\hW_{n_1-n_2}\bigr),
\end{equation}
and $\Phi_k=0$ whenever $\abs k>2\pi \nband$.
\end{lemma}

\begin{proof}
Multiplying the two finite sums gives, for $0\le n<\nband$,
\[
  \hW_n=\frac2{\nband}\sum_{n'=1}^{\nband-n-1}
  \sin\frac{\pi n'}{\nband}\,\sin\frac{\pi(n'+n)}{\nband} ,
\]
where the sum is empty for $n=\nband-1$. Writing twice the product of sines as a
difference of cosines and summing the cosine progression gives the stated
formula. The rotations of the lattice act on the indices by iterating
\begin{equation}\label{eq:rotation}
  (n_1,n_2)\mapsto(-n_2,\,n_1-n_2)
\end{equation}
and by negation, and the reflections produce the same three products. This proves
\eqref{eq:Phi}. If $\Phi_k\ne0$, then two of the integers $n_1,n_2,n_1-n_2$ have
absolute value less than $\nband$. The form $n_1^2-n_1n_2+n_2^2$ can be written
as the same form, up to the sign of the mixed term, in any two of these integers.
It is therefore at most $3\nband^2$, and $\abs k\le2\pi \nband$ by
\eqref{eq:wavevector}.
\end{proof}

Combining the reflection and inversion symmetries, we find that the multiplier of
$\cA_j$ at $k$ is
\begin{equation}\label{eq:Amultiplier}
  \hA_j(k)=\Phi_k\cdot\frac13\sum_{(n_1',n_2')}
  \cos\Bigl(\frac{\pi n_1'j_1}{24}\Bigr)
  \cos\Bigl(\frac{\pi(2n_2'-n_1')j_2}{72}\Bigr),
\end{equation}
where the sum runs over $(n_1,n_2)$ and its first two iterates under
\eqref{eq:rotation}. Hence
\begin{equation}\label{eq:multipliers}
  \hal_k=\sum_{j=0}^{324}\alpha_j\hA_j(k),\qquad
  \hbe_k=\sum_{j=0}^{324}\beta_j\hA_j(k),\qquad
  \ell_k=1-\hal_k+2\hbe_k .
\end{equation}
By Lemma~\ref{lem:smoothing}, $\ell_k=1$ for $\abs k>2\pi \nband=152\pi$. For
$k=0$ and for every orbit with $0<\abs k\le176\pi$ the verifier checks that
$\ell_k$ has a strictly positive lower bound. The hypotheses of
Proposition~\ref{prop:square} are therefore satisfied.

\subsection{Reduction to a radial function}\label{subsec:reduction}

For a function $f$ on $[0,60]$ write
\[
  \Av[f]=\frac1{240}\sum_{i\ne i'}f(d_{ii'})
\]
for the average over the $240$ ordered pairs of distinct indices. Let
$J_0(x)=(2\pi)^{-1}\int_0^{2\pi}\cos(x\cos\phi)\dd\phi$ and $J_1=-J_0'$. For a
wave vector $k\ne0$, not necessarily in $\Lambda^*$,
\begin{equation}\label{eq:charactersum}
  \EE_\theta\Bigl|\sum_{i=1}^{16}\ee^{\ii k\cdot O_\theta a_i}\Bigr|^2
  =16+240\Av\bigl[J_0(\abs k\,\cdot)\bigr].
\end{equation}
In particular $\Av[\tfrac1{15}+J_0(\kappa\,\cdot)]\ge0$ for every $\kappa>0$.
Let
\begin{equation}\label{eq:Psi}
  \Psi(d)=\sum_\kappa\psi_\kappa\Bigl(\frac1{15}+J_0(\kappa d)\Bigr),
\end{equation}
where $\kappa$ runs over the frequencies of the certificate and
$\psi_\kappa\ge0$ are their weights. Then $\Av[\Psi]\ge0$.

For $k\in\Lambda^*\setminus\{0\}$, integration in polar coordinates and the
identity $(xJ_1(x))'=xJ_0(x)$ give
\begin{equation}\label{eq:diskcoefficients}
  \widehat\chi_k=-\frac{\pi J_1(\abs k)}{\sqrt3\,\abs k},\qquad
  (\widehat{\chi_\circ})_k=\frac{\pi J_1(\abs k/12)}{12\sqrt3\,\abs k}.
\end{equation}
Let $\widehat g_k$ and $\widehat\zeta_k$ be the Fourier coefficients of $g$ and
$\zeta$, which are real by symmetry. The nonconstant Fourier coefficients in
$\xi$ of all pose functions considered here contain the common factor
$\sum_i\ee^{\ii k\cdot O_\theta a_i}$. We denote by a star the \emph{reduced
coefficient} obtained by removing this factor. Then $G^*_k=\widehat g_k$ and
\begin{equation}\label{eq:reduced}
\begin{aligned}
  F^*_k&=\widehat\chi_k\sum_{j=1}^{324}\gamma_{j-1}\hA_j(k)
     +(\widehat{\chi_\circ})_k\sum_{j=0}^{324}\gamma_{324+j}\hA_j(k),\\
  X^*_k&=\widehat\chi_k+\widehat\zeta_k,\qquad
  Z^*_k=X^*_k-\tfrac1{12}\widehat\chi_k,\\
  \Gamma^*_k&=\widehat g_k+X^*_k+F^*_k+\hbe_kZ^*_k .
\end{aligned}
\end{equation}
Define
\begin{equation}\label{eq:ck}
  c_k=\frac{(\Gamma^*_k)^2}{\ell_k}-(X^*_k)^2-2X^*_k\,\widehat g_k
\end{equation}
and
\begin{equation}\label{eq:R}
  \cR(d)=\frac{\bar\Gamma^2}{\ell_0}-\bar X^2-2\bar X\bar G+\Psi(d)
  +\sum_{k\in\Lambda^*\setminus\{0\}}c_k\bigl(16+240J_0(\abs kd)\bigr).
\end{equation}

\begin{proposition}\label{prop:radial}
The series \eqref{eq:R} converges absolutely, and
\[
  0\le\EE\bigl[S\,\Sigma_\omega\bigr]+\Av[\cR].
\]
\end{proposition}

\begin{proof}
For $\abs k>2\pi \nband$ we have $F^*_k=\hal_k=\hbe_k=0$ and $\ell_k=1$, so
\begin{equation}\label{eq:tailcoefficient}
  c_k=(\widehat g_k+X^*_k)^2-(X^*_k)^2-2X^*_k\widehat g_k=\widehat g_k^{\,2}.
\end{equation}
Since $g$ is square integrable and $J_0$ is bounded, the series converges
absolutely. Applying Parseval's identity in $\xi$ and then
\eqref{eq:charactersum} to the last two terms of \eqref{eq:square} gives
$\Av[\cR-\Psi]$. The claim follows from Proposition~\ref{prop:square} and
$\Av[\Psi]\ge0$.
\end{proof}

\section{Velocity fields and the repair of a singleton}\label{sec:motions}

In this section we use cell coordinates. Disks are indexed by
$\lambda=(\lambda_1,\lambda_2)\in\ZZ^2$ with $\lambda_1\equiv\lambda_2\pmod2$,
and the initial center of disk $\lambda$ is
$z_\lambda=(\sqrt3\lambda_1,\lambda_2)$.

\subsection{The velocity fields}\label{subsec:fields}

A velocity field assigns to every disk a constant velocity $v_\lambda$, so that
the center at time $t\ge0$ is $z_\lambda+tv_\lambda$. The velocities are encoded
by two projections $u^+_\lambda,u^-_\lambda$ through
\begin{equation}\label{eq:velocity}
  v_\lambda=\Bigl(\frac{u^+_\lambda+u^-_\lambda}2,\
  \frac{\sqrt3\,(u^+_\lambda-u^-_\lambda)}2\Bigr).
\end{equation}
The scalar products of $v_\lambda$ with the three contact steps $(\sqrt3,1)$,
$(\sqrt3,-1)$ and $(0,2)$ are $\sqrt3$ times $u^+_\lambda$, $u^-_\lambda$ and
$u^+_\lambda-u^-_\lambda$, respectively.

Each velocity field takes at most $49$ values, one for each of $49$
\emph{labels}. The first $37$ labels are the individual disks with
$\abs{\lambda_1}\le3$ and $\abs{\lambda_1}+\abs{\lambda_2}\le6$. We call this set
the \emph{interior patch}. The remaining disks are divided into six rays and the
six open sectors between them, and the velocity is constant on each of these
twelve classes. To find the class of an exterior disk, iterate
\begin{equation}\label{eq:labelmap}
  (\lambda_1,\lambda_2)\mapsto
  \Bigl(\frac{\lambda_1+\lambda_2}2,\ \frac{\lambda_2-3\lambda_1}2\Bigr),
\end{equation}
which is the rotation by $-60$ degrees, until $\lambda_1>0$ and
$-\lambda_1\le\lambda_2<\lambda_1$. If this takes $n\in\{0,\dots,5\}$
iterations, the disk belongs to ray $n$ when the final index satisfies
$\lambda_2=-\lambda_1$, and to sector $n$ otherwise. The certificate for sixteen
sites contains $80$ velocity fields. All values of $u^+$ and $u^-$ are integer
multiples of $1/720$. Figure~\ref{fig:sector} illustrates the fundamental miss
sector together with one of the velocity fields.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_sector_velocity.pdf}
\caption{(a)~The $12$-fold fundamental miss sector in cell coordinates with its
$16\times16$ cell partition. The horizontal axis, marked $X$ in the drawing, is
the coordinate $p_x$ of the text and is unrelated to the observable $X$ of
\eqref{eq:XYZ}. The origin disk moves rightward at velocity~$v_0$ to cover a
missed site~$p$. (b)~One of the $80$ verified monotone velocity fields, showing
the $37$-disk interior patch, the six exterior rays separating the six open
sectors, and the disk velocities (all with $\abs{v_\lambda}\le19/12$).}
\label{fig:sector}
\end{figure}

\begin{lemma}\label{lem:packing}
Suppose that, for all $\lambda$,
\begin{equation}\label{eq:monotone}
  u^+_{\lambda+(1,1)}\ge u^+_\lambda,\qquad
  u^-_{\lambda+(1,-1)}\ge u^-_\lambda,\qquad
  (u^+-u^-)_{\lambda+(0,2)}\ge(u^+-u^-)_\lambda .
\end{equation}
Then the centers $z_\lambda+tv_\lambda$ are at mutual distances at least two for
every $t\ge0$ such that $t\abs{v_\lambda}\le0.7$ for all $\lambda$. If moreover
$\abs{u^+_\lambda}$, $\abs{u^-_\lambda}$ and $\abs{u^+_\lambda-u^-_\lambda}$ are
at most $19/12$ for all $\lambda$, then $\abs{v_\lambda}\le19/12$, and all
$t\in[0,42/95]$ are admissible. It suffices to test \eqref{eq:monotone} for
starting indices with $\abs{\lambda_1}\le9$ and $\abs{\lambda_2}\le18$.
\end{lemma}

\begin{proof}
Let two disks be initially in contact, with separation $\Delta z$,
$\abs{\Delta z}=2$, and velocity difference $\Delta v$. Orienting $\Delta z$
along one of the three steps, we have $\Delta z\cdot\Delta v\ge0$ by
\eqref{eq:monotone}, and
\[
  \abs{\Delta z+t\Delta v}^2
  =4+2t\,\Delta z\cdot\Delta v+t^2\abs{\Delta v}^2\ge4 .
\]
Two disks not in contact start at distance at least $2\sqrt3$. If each center
moves by at most $0.7$, their distance remains at least $2\sqrt3-1.4>2$.

By \eqref{eq:velocity},
$\abs{v_\lambda}^2=(u^+_\lambda)^2-u^+_\lambda u^-_\lambda+(u^-_\lambda)^2$. This
convex form attains its maximum over the hexagon described by the three bounds
at a vertex, where it equals $(19/12)^2$. Since $(19/12)(42/95)=0.7$, the second
assertion follows.

It remains to justify the finite test. Introduce the coordinates
$\lambda'=(\lambda_1+\lambda_2)/2$ and $\lambda''=(\lambda_1-\lambda_2)/2$. The
interior patch is given by
$\max\{\abs{\lambda'},\abs{\lambda''},\abs{\lambda'+\lambda''}\}\le3$, and each
step changes each of the three integers $\lambda'$, $\lambda''$,
$\lambda'+\lambda''$ by at most one. All steps with an endpoint in the patch lie
in the tested range. The label of an exterior disk depends only on the signs of
the three integers, with zero counted separately.

Consider a step with both endpoints outside the patch. If neither endpoint lies
on a ray, no sign can change along the step, so the two labels agree. If both
endpoints lie on rays, they lie on the same ray, because outside the patch
different rays are more than one step apart, and the two labels agree again. In
these two cases \eqref{eq:monotone} holds trivially, with equality. If exactly
one endpoint lies on a ray, replace it by the point of the same ray at which the
maximum of the three absolute values is five, and take the same directed step,
or the reversed step if that endpoint comes second. The two nonzero integers
keep their signs, while the third changes from zero by the original increment.
The pair of labels is therefore the same as for a step in the tested range.
\end{proof}

The verifier checks the hypotheses of Lemma~\ref{lem:packing}, including the
bounds by $19/12$, in integer arithmetic for all $80$ fields.

\subsection{The origin velocity and the contact time}

The disk at the origin is the one that moves toward the missed point. All
velocity fields in this paper satisfy
\begin{equation}\label{eq:origin}
  u^+_0+u^-_0=2,\qquad \abs{u^+_0-u^-_0}\le\tfrac23 .
\end{equation}
By \eqref{eq:velocity} these conditions are equivalent to
\begin{equation}\label{eq:originvelocity}
  v_{0,x}=1,\qquad \abs{v_{0,y}}\le\frac{\sqrt3}3 .
\end{equation}
The $80$ fields for sixteen sites satisfy the stronger bound
$\abs{u^+_0-u^-_0}\le\frac12$, that is, $\abs{v_{0,y}}\le\sqrt3/4$. The weaker
bound \eqref{eq:origin} is the one that holds for the fields of
Section~\ref{sec:triangle}.

\begin{lemma}\label{lem:contact}
Let $p$ be a point of the miss sector \eqref{eq:sector}, so that $\abs p\ge1$,
and let $v_0$ satisfy \eqref{eq:originvelocity}. Then
\[
  p\cdot v_0\ge\frac{\sqrt3}3>0,\qquad
  (p\cdot v_0)^2-\abs{v_0}^2\bigl(\abs p^2-1\bigr)>0 ,
\]
and the smaller solution of $\abs{p-tv_0}=1$,
\begin{equation}\label{eq:tau}
  \tau=\frac{\abs p^2-1}
  {p\cdot v_0+\sqrt{(p\cdot v_0)^2-\abs{v_0}^2(\abs p^2-1)}},
\end{equation}
satisfies $0\le\tau\le\frac13<\frac{42}{95}$. Moreover $\abs{p-tv_0}<1$ for all
$t>\tau$ sufficiently close to $\tau$.
\end{lemma}

\begin{proof}
Since $p_x\ge h(y)\ge\sqrt3/2$ and $0\le y\le1/2$, we have
$p\cdot v_0\ge\sqrt3/2-\sqrt3/6=\sqrt3/3$. We also need a bound that depends on
$y$. From $\sqrt{1-y^2}\ge1-y$ and $\sqrt3/3<1$,
\[
  p\cdot v_0\ge\sqrt{1-y^2}-\frac{\sqrt3}3\,y\ge1-2y\ge0 .
\]
For fixed $y$ the quantity $\abs p^2-1$ is largest at $s=1$, so
\[
  \abs p^2-1\le\frac{(2-y)^2}3+y^2-1=\frac{(1-2y)^2}3 .
\]
Since $\abs{v_0}^2\le4/3$, the discriminant is at least
$(1-2y)^2(1-\tfrac49)$, which is positive for $y<1/2$. For $y=1/2$ we have
$\abs p=1$, and the discriminant equals $(p\cdot v_0)^2>0$. In the first case
\eqref{eq:tau} gives
$\tau\le(\abs p^2-1)/(p\cdot v_0)\le(1-2y)/3\le1/3$, and in the second $\tau=0$.
The derivative of $\abs{p-tv_0}^2$ at $t=\tau$ is minus twice the square root of
the discriminant, hence negative, which proves the last assertion.
\end{proof}

By Lemmas~\ref{lem:packing} and~\ref{lem:contact}, each of the $80$ fields keeps
the disks disjoint up to and slightly beyond the contact time $\tau$. The
verifier does not rely on the bound $\tau\le1/3$. It encloses $\tau$ on every box
and checks the displacement bound $\tfrac{19}{12}\tau<0.7$ directly
(Subsection~\ref{subsec:contactbox}).

\subsection{The loss function}\label{subsec:loss}

The certificate assigns to each of the $256$ cells finitely many fields $e$ with
nonnegative weights. These weights are integer multiples of $10^{-9}$, and the
verifier checks that they have sum one in every cell. For $p$ in the cell let
$\rho_e(p)$ be these weights, and let $\tau_e(p)$ be the contact time
\eqref{eq:tau} for the field $e$.

\begin{definition}\label{def:loss}
For $p$ in the miss sector and $\bx\in\RR^2$, let $\lost_e(p,\bx)$ be equal to
one if the point $p+\bx$ is covered by the initial packing $\{z_\lambda\}$ but
not by the packing $\{z_\lambda+\tau_e(p)v_\lambda\}$ at contact, and zero
otherwise. For $d\ge0$ let $\loss_e(p,d)$ be the mean of $\lost_e(p,\bx)$ over
the directions of a vector $\bx$ of length $d$. Put
\begin{equation}\label{eq:D}
  \cD(d)=240\int\omega(p)\sum_e\rho_e(p)\,\loss_e(p,d)\dd\fm(p).
\end{equation}
\end{definition}

\begin{proposition}\label{prop:repair}
For the fixed counterexample, $\EE[S\,\Sigma_\omega]\le\Av[\cD]$.
\end{proposition}

\begin{proof}
Fix an index $i$ and consider poses in which site $i$ is missed. Apply the
lattice translation and symmetry that bring $p_i$ to a point $p$ of the miss
sector, and apply the same isometry to all sites, so that the other sites, the
\emph{partners} of $i$, keep their planar positions relative to site $i$. Only
the initial packing is periodic. The torus position $p_i$ is independent of the
rotation $\theta$, and the folding isometry depends only on $p_i$. Conditional
on $p$, the direction from site $i$ to any given partner is therefore uniform.

Let $e$ be a field with $\rho_e(p)>0$. Suppose that all partners are covered
initially and that they are all still covered at time $\tau_e(p)$. There are
finitely many partners and the disks are open, so all partners remain covered
for a short time after $\tau_e(p)$. By Lemma~\ref{lem:contact} site $i$ is
covered at such times as well, and by Lemma~\ref{lem:packing} the disks are
still disjoint. Applying the inverse isometry would give a cover of the
counterexample. Hence at least one partner is covered initially and missed at
contact, and
\[
  \one\{\text{all partners are initially covered}\}
  \le\#\{\text{partners initially covered and missed at contact}\}.
\]
If the event on the left fails, the inequality is trivial.

Average this inequality over the directions given $p$, then over $e$ with
weights $\rho_e(p)$, and integrate against $\omega\dd\fm$. The last step
preserves the inequality because $\omega>0$ on every cell by
\eqref{eq:inputchecks}. Because $\omega$ vanishes where $\chi=0$, the quantity
$S\,\Sigma_\omega$ is the sum over $i$ of $\omega(p_i)$ times the indicator that
$i$ is missed and all its partners are covered. Summing over $i$ gives the
claim.
\end{proof}

The proof uses only the uniform distribution of each partner's direction given
$p$. It does not condition on whether the other sites are covered, and it
requires no independence between partners.

\subsection{The certified inequality and the proof of Theorem~\ref{thm:sixteen}}

\begin{proposition}[computer-assisted]\label{prop:certificate}
For the certificate data of Subsections~\ref{subsec:data}, \ref{subsec:fields}
and~\ref{subsec:loss},
\begin{equation}\label{eq:certificate}
  \cD(d)+\cR(d)<-\frac3{64}\qquad\text{for all }0\le d\le60 .
\end{equation}
\end{proposition}

The bounds behind this proposition and the outcome of the computation are given
in Section~\ref{sec:enclosures}. The arithmetic model and the data files are
described in Section~\ref{sec:verification}. A second proof of the same
inequality, carried out inside Lean, is described in
Subsection~\ref{subsec:lean}.

\begin{proof}[Proof of Theorem~\ref{thm:sixteen}]
If the theorem were false, there would be a counterexample as fixed after
Lemma~\ref{lem:diameter}, with all $d_{ii'}\in[0,60]$. By
Propositions~\ref{prop:radial} and~\ref{prop:repair},
\begin{equation}\label{eq:final}
  0\le\Av[\cD+\cR].
\end{equation}
Proposition~\ref{prop:certificate} gives $\Av[\cD+\cR]<-3/64$, a contradiction.
\end{proof}

\section{Interval certification for sixteen sites}\label{sec:enclosures}

Subsections~\ref{subsec:orbits}--\ref{subsec:interpolation} enclose $\cR$, and
Subsections~\ref{subsec:arcs}--\ref{subsec:adaptive} enclose $\cD$. The same
estimates are used again for seventeen sites.

\subsection{Orbits and spatial coefficients}\label{subsec:orbits}

Let $K=176$. The terms of \eqref{eq:R} with $\abs k\le K\pi$ are enclosed
individually. Representatives of the orbits of $\Lambda^*\setminus\{0\}$ under
the lattice symmetries are taken in the sector $n_1>0$, $0\le2n_2\le n_1$, which
lies between the angles $-30$ and $0$ degrees. An orbit has six elements if its
representative lies on a boundary ray of this sector and twelve otherwise. By
\eqref{eq:wavevector} the condition $\abs k\le K\pi$ is
$4(n_1^2-n_1n_2+n_2^2)\le3K^2$. In the sector
$n_1^2-n_1n_2+n_2^2\ge\tfrac34n_1^2$, so it suffices to consider $n_1\le176$.

Let $f$ be one of the functions $g,\zeta$. Folding the integral as in
Subsection~\ref{subsec:sector}, we find that $\widehat f_k$ is the average over
the three index pairs $(n_1',n_2')$ of \eqref{eq:Amultiplier} of
\begin{equation}\label{eq:spatial}
  \int_0^{1/2}2\sqrt3\,\cos(\pi n_1'y)
  \int_{h(y)}^{h(y)+w(y)}f(p_x,y)
  \cos\Bigl(\frac{\pi(2n_2'-n_1')p_x}{\sqrt3}\Bigr)\dd p_x\dd y .
\end{equation}
The inner integral splits into sixteen intervals on which $f$ is constant. It is
evaluated by differences of sines, or by lengths at zero frequency. The measure
of a single cell is the corresponding integral at zero frequency, with $f$
replaced by the indicator of the cell. It depends only on the row.

For the outer integral we use $320$ equal panels aligned with the rows and the
ten-point Gauss--Legendre rule on each. The three-term recurrence encloses the
signs of the Legendre polynomial $\Leg_{10}$ at the endpoints of ten disjoint
brackets, which proves that the brackets contain all of its roots. The rule is
exact through degree $19$ and has the positive weights
$2(1-x^2)/(100\Leg_9(x)^2)$ at the roots $x$ of $\Leg_{10}$ in $[-1,1]$. The
weights are enclosed by evaluation on the brackets.

\begin{lemma}\label{lem:quadrature}
The total quadrature error in \eqref{eq:spatial} is less than $10^{-12}$. For
the measure of a cell it is less than $10^{-14}$.
\end{lemma}

\begin{proof}
On each panel continue the integrand analytically in $y$ to the complex disk of
radius $1/128$ about the midpoint, keeping the row values of $f$. On this disk
$\abs y<0.51$, the square root is analytic, and $\abs{h'}<0.6$. For fixed real
$s\in[0,1]$ the abscissa $p_x=(1-s)h(y)+s(2-y)/\sqrt3$ satisfies
$\abs{\Im p_x}\le0.6/128$, and $\abs w<3$. Both component frequencies are less
than $704$ in absolute value. After writing the inner integral in the variable
$s$, the product of cosines is at most $\exp(704\cdot1.6/128)<10^4$ in modulus.
Since $\abs f\le2$, the number $2\cdot10^6$ bounds the full integrand. The
half-length of a panel is $1/1280$, one tenth of the radius of the disk. By
Cauchy's estimates the Taylor remainder after degree $19$ is at most
$2\cdot10^6\cdot10^{-20}/0.9$. The integral and the positive quadrature rule both
have total mass $1/2$ over all panels, which gives the first bound. For the
measure of a cell the integrand is $2\sqrt3\,w/16$, which is bounded by $1$, and
the second bound follows in the same way.
\end{proof}

The enclosures of the integrals \eqref{eq:spatial} and of the cell measures are
widened by $10^{-12}$ and $10^{-14}$, respectively.

\subsection{Bessel functions}

For small arguments we use the series
\begin{equation}\label{eq:besselseries}
  J_\nu(x)=\Bigl(\frac x2\Bigr)^\nu\sum_{n=0}^\infty
  \frac{(-x^2/4)^n}{n!\,(n+\nu)!},\qquad \nu\in\{0,1\},
\end{equation}
obtained by integrating the exponential series and differentiating. In the
branch where it is used, $x<12.01$, and the sum is evaluated by Horner's rule
through $n=32$. The series alternates with decreasing terms from that point on,
and the remainder is at most $7\cdot37^{33}/(33!)^2<10^{-18}$. At distance zero
the radial sum uses $J_0(0)=1$.

\begin{lemma}\label{lem:bessel}
Let $x>0$ and $\env(x)=\sqrt{2/(\pi x)}$, and define $T_0(x)=1$ and
\[
  T_{n+1}(x)=T_n(x)\,\frac{(2n+1)^2}{8(n+1)x}.
\]
For $\nu\in\{0,1\}$ and every integer $n_*\ge1$, the difference between
$J_\nu(x)$ and
\begin{equation}\label{eq:besselexpansion}
  \env(x)\,\Re\Bigl[\ee^{\ii(x-\pi/4-\nu\pi/2)}\sum_{n=0}^{n_*-1}(-\ii)^n
  T_n(x)\Bigl(1+\frac{\ii\nu(n+\frac12)}x\Bigr)\Bigr]
\end{equation}
is at most $\env(x)\,T_{n_*}(x)\bigl(1+\nu(n_*+\tfrac12)/x\bigr)$ in absolute
value. Moreover
\begin{equation}\label{eq:envelope}
  \abs{J_0(x)}\le\env(x),\qquad
  \abs{J_1(x)}\le\env(x)\Bigl(1+\frac1{2x}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
In this proof $t$ and $r$ are integration variables. Start from
$J_0(x)=\pi^{-1}\int_{-1}^1\ee^{\ii xt}(1-t^2)^{-1/2}\dd t$ and deform the path
into the two vertical half-lines in the upper half-plane that start at $\pm1$,
using the branch of the square root that is positive on $(-1,1)$. The integral
over the top segment tends to zero by exponential decay. Small arcs around the
endpoints do not contribute in the limit, because the singularities are of
inverse square root type. The left half-line contributes the complex conjugate
of the right one. On the right, $t=1+\ii r$ and
$1-t^2=-2\ii r(1+\ii r/2)$. With the downward orientation of that side
this gives, for $\nu=0$,
\begin{equation}\label{eq:besselintegral}
  J_\nu(x)=\frac{\sqrt2}\pi\,\Re\Bigl[\ee^{\ii(x-\pi/4-\nu\pi/2)}
  \int_0^\infty \ee^{-xr}r^{-1/2}(1+\ii r)^\nu
  \Bigl(1+\frac{\ii r}2\Bigr)^{-1/2}\dd r\Bigr],
\end{equation}
and the case $\nu=1$ follows from $J_1=-J_0'$. Taking absolute values in
\eqref{eq:besselintegral}, with $\abs{1+\ii r/2}\ge1$ and
$\abs{1+\ii r}\le1+r$, gives \eqref{eq:envelope}.

Now expand only the factor $(1+\ii r/2)^{-1/2}$ in powers of $r$ through degree
$n_*-1$. Since $\abs{1+\ii r/2}\ge1$ on the ray of integration, the modulus of
each derivative of this factor is largest at $r=0$, and the Taylor remainder is
bounded by the modulus of the term of degree $n_*$. Integrating the powers with
the gamma integral gives \eqref{eq:besselexpansion} and the stated error.
\end{proof}

The number $n_*$ may be chosen separately for each argument. From the integral
defining $J_0$ we also have $\abs{J_0}\le1$ and $\abs{J_0''}\le\frac12$.

\subsection{The infinite tail}

Let
\begin{equation}\label{eq:tail}
  \cE=\int g^2-\Bigl(\int g\Bigr)^2-\sum_{0<\abs k\le K\pi}\widehat g_k^{\,2}.
\end{equation}
By Parseval's identity $\cE=\sum_{\abs k>K\pi}\widehat g_k^{\,2}$. The first two
integrals are computed from the cell measures, and the sum uses the orbit
multiplicities. Since $K\pi>2\pi \nband$, equation \eqref{eq:tailcoefficient}
applies to all omitted terms of \eqref{eq:R}. Their constant part is exactly
$16\cE$. On a distance interval with left endpoint $d_-$, the remaining part is
at most
\begin{equation}\label{eq:tailbound}
  240\,\cE\min\{1,\env(K\pi d_-)\},
\end{equation}
where the minimum is taken to be one when $d_-=0$.

\subsection{Interpolation in the distance}\label{subsec:interpolation}

The finite part of $\cR$, including the plane waves of \eqref{eq:Psi}, is
grouped by equal frequencies into a constant and finitely many terms
$cJ_0(\kappa d)$, where $c$ is the total coefficient at the frequency
$\kappa$. On an interval $[d_-,d_+]$ the upper bound for $\cR$ is the linear
interpolant between upper enclosures at the two endpoints, raised by
\eqref{eq:tailbound} and by
\begin{equation}\label{eq:interpolation}
  \frac{(d_+-d_-)^2}8\sum_{(\kappa,c)}\abs c\,\kappa^2\,\cU(\kappa d_-).
\end{equation}
Here $\cU(x)=\frac12$ for $x\le1$, and for $x>1$
\[
  \cU(x)=\min\Bigl\{\frac12,\
  \env(x)\Bigl(1+\frac1x\Bigl(1+\frac1{2x}\Bigr)\Bigr)\Bigr\}.
\]
By $J_0''(x)=-J_0(x)+J_1(x)/x$ and \eqref{eq:envelope}, $\cU$ is a nonincreasing
upper bound for $\abs{J_0''}$, and \eqref{eq:interpolation} is the standard
remainder of linear interpolation. All products are evaluated in interval
arithmetic.

The interval widths are $0.00025$ up to $d=3$, then $0.002$ up to $d=8$ and
$0.005$ up to $d=60$, which gives $24{,}900$ \emph{radial intervals}. The two
raised upper bounds at the ends of each radial interval are rounded up to
multiples of $10^{-8}$.

\subsection{Arcs}\label{subsec:arcs}

Let $d>0$; short distances are treated in Subsection~\ref{subsec:short}. A disk
whose center has offset of length $r$ from $p$ covers an arc of the circle of
radius $d$ about $p$. The arc is centered at the argument of the offset and has
half-width
\begin{equation}\label{eq:arccos}
  \arccos\bigl(\min\{1,\cosf(r,d)\}\bigr),\qquad
  \cosf(r,d)=\frac{r^2+d^2-1}{2rd}.
\end{equation}
In both packings $r\ge1$. Initially this holds because $p$ is missed. At contact
it holds because the origin disk touches $p$ and the other disks are disjoint
from it. In particular $\cosf(r,d)>0$.

To bound $\loss_e(p,d)$ from above, we add the lengths of the arcs of the
initial disks and subtract the lengths of their intersections with arcs at
contact. A disk with $v_\lambda=0$ contributes no loss. For every other initial
disk we subtract its intersection with its own arc at contact, and possibly with
the arcs of some neighboring disks at contact. Omitting a subtraction can only
increase the bound. The arcs that are used belong to distinct disks at contact
and have disjoint interiors.

The initial centers considered are those with $\abs{\lambda_1}\le37$ and
$\abs{\lambda_2}\le63$. This suffices, since $d\le60$ and $\abs p\le2/\sqrt3$,
while every omitted center has distance greater than $61$ from $p$. Moreover
$\abs{p-(1,\frac14)}<0.3125$, because $\abs{p_x-1}<0.16$ and
$\abs{y-\frac14}\le\frac14$. The disks relevant to a block of distances can
therefore be selected by their distance from the fixed point $(1,\frac14)$, with
a margin of $0.3125$.

\subsection{Position and contact time on a box}\label{subsec:contactbox}

A \emph{box} is the product of a square subcell in the parameters $(2y,s)$ and a
distance interval. Quantities without further marking are evaluated at the
midpoint of the box, and linear changes are linear forms in normalized variables
ranging over $[-1,1]$. Let $\delta_y$ and $\delta_s$ be the half-lengths of the
box in $y$ and $s$. The linear coefficients of the change of $p$ are
\[
  p^{(y)}=\bigl((h'+s\,w')\delta_y,\ \delta_y\bigr),\qquad
  p^{(s)}=(w\,\delta_s,\,0).
\]
Since $w''=-h''$ and $\frac12\abs{h''}\le4/(3\sqrt3)<0.8$ for
$0\le y\le\frac12$, the remaining position error has norm at most
\begin{equation}\label{eq:errp}
  \varepsilon_p=0.8(1-s)\delta_y^2+\delta_y\delta_s\bigl(\abs{w'}+0.8\delta_y\bigr).
\end{equation}

Let $\tau$ be the contact time \eqref{eq:tau} at the midpoint. By
\eqref{eq:originvelocity} the denominator is positive, and the verifier also
checks that the discriminant is positive. Put
\[
  \nn=p-\tau v_0,\qquad V=\nn\cdot v_0>0,\qquad
  \tau^{(y)}=\frac{\nn\cdot p^{(y)}}{V},\qquad
  \tau^{(s)}=\frac{\nn\cdot p^{(s)}}{V},
\]
so that $\abs{\nn}=1$, and define
\begin{equation}\label{eq:errtau}
\begin{gathered}
  \elin=\abs{p^{(y)}-\tau^{(y)}v_0}
     +\abs{p^{(s)}-\tau^{(s)}v_0}+\varepsilon_p,\\
  \epre=\frac2{V}\Bigl(\varepsilon_p
     +\frac{\elin^2}2\Bigr),\qquad
  \varepsilon_\tau=\frac1{V}\Bigl(\varepsilon_p
     +\frac{(\elin+\abs{v_0}\,\epre)^2}2\Bigr).
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:contacterror}
Suppose that $\varepsilon_\tau\le\epre$ and
$V>\abs{v_0}(\elin+\abs{v_0}\,\epre)$.
Then throughout the box the contact time differs from its linear prediction,
with coefficients $\tau^{(y)}$ and $\tau^{(s)}$, by at most $\varepsilon_\tau$,
and the crossing is inward.
\end{lemma}

\begin{proof}
At a point of the box let $\Delta p$ be the change of $p$, with nonlinear part
$\Delta_2p$. Let $\Delta_1\tau$ be the linear change of $\tau$, and write the
time as $\tau+\Delta_1\tau+\Delta_2\tau$. Expanding the squared contact equation
and dividing by two gives
\[
  -V\,\Delta_2\tau+\nn\cdot\Delta_2p
  +\tfrac12\bigl|\Delta p-(\Delta_1\tau+\Delta_2\tau)v_0\bigr|^2=0 .
\]
For $\abs{\Delta_2\tau}\le\epre$ the last two terms together are at most
$V\varepsilon_\tau\le V\epre$ in absolute value. The left side therefore changes
sign between $\Delta_2\tau=-\epre$ and $\Delta_2\tau=\epre$, and the root in
between satisfies $\abs{\Delta_2\tau}\le\varepsilon_\tau$. The second hypothesis
shows that $\abs{p-tv_0}^2$ is strictly decreasing in $t$ throughout the bracket.
\end{proof}

The verifier uses an upper bound for $\epre$ and checks both hypotheses. Since
$p$ lies on or outside the unit circle and $p\cdot v_0>0$, the inward root is
nonnegative. It is also checked that $\frac{19}{12}$ times the upper bound for
the contact time is below $0.7$. These checks are made for every cell and every
field assigned to it, whether or not the corresponding boxes are later discarded.

\subsection{Offsets}

Consider the offset from $p$ of disk $\lambda$, either initially or at contact.
In the initial case use velocity zero in place of $v_\lambda$. The linear
coefficients of the offset are $\tau^{(y)}v_\lambda-p^{(y)}$ and
$\tau^{(s)}v_\lambda-p^{(s)}$, and the error is at most
\begin{equation}\label{eq:erroffset}
  \varepsilon_\lambda=\varepsilon_p+\abs{v_\lambda}\varepsilon_\tau .
\end{equation}
Let $r$ be the length of the offset at the midpoint. Resolve the changes into
components parallel and perpendicular to the midpoint offset, let
$\Delta_\parallel$ and $\Delta_\perp$ bound the absolute values of the two
components including $\varepsilon_\lambda$, and suppose that
$r_-=r-\Delta_\parallel>0$. The change of length is the linear parallel component
plus a remainder
\begin{equation}\label{eq:errlength}
  \varepsilon_r\in[-\varepsilon_\lambda,\varepsilon_\lambda]
  +\Bigl[0,\frac{\Delta_\perp^2}{2r_-}\Bigr],
\end{equation}
as one sees by rationalizing the square root. The change of phase is the
arctangent of the perpendicular component divided by the new parallel component.
It equals the linear perpendicular component divided by $r$, with an error of at
most
\begin{equation}\label{eq:errphase}
  \frac{\varepsilon_\lambda}r+\frac{\Delta_\parallel\Delta_\perp}{r\,r_-}
  +\frac13\Bigl(\frac{\Delta_\perp}{r_-}\Bigr)^3 .
\end{equation}
For the origin disk at contact the length is identically one, and only the phase
requires an estimate.

\subsection{One-sided bounds for the half-widths}

Let $\cosf=\cosf(r,d)$ at the midpoint and
\[
  \cosf_r=\frac{\partial\cosf}{\partial r}=\frac1d-\frac{\cosf}r,\qquad
  \cosf_d=\frac{\partial\cosf}{\partial d}=\frac1r-\frac{\cosf}d .
\]
Let $\Delta r$ and $\Delta d$ be the changes of length and distance. As affine
approximation to the change of the cosine we take
$\cosf_r(\Delta r-\varepsilon_r)+\cosf_d\Delta d$, in which
$\Delta r-\varepsilon_r$ is the linear parallel component. Direct subtraction
shows that the residual is
\begin{equation}\label{eq:residual}
  \cosf_r\varepsilon_r+
  \frac{\dfrac{(d^2-1)(\Delta r)^2}{r^2}+\dfrac{(r^2-1)(\Delta d)^2}{d^2}
  -\Bigl[\dfrac{r^2+d^2+1}{rd}
  +2\bigl(\cosf_r\Delta r+\cosf_d\Delta d\bigr)\Bigr]
  \Delta r\,\Delta d}{2(r+\Delta r)(d+\Delta d)},
\end{equation}
which is enclosed by interval arithmetic. An arc that is absent on the whole box
is skipped. Otherwise the range of the cosine is clipped to an interval
$[\cosf_-,\cosf_+]\subset[0,1]$, on which the arccosine is decreasing and
concave.

For the half-width of an initial arc we need an upper bound. We use the tangent
of the arccosine at the midpoint cosine together with the lower endpoint of the
residual. If the derivative may be singular or the range may exceed one, we use
the constant $\arccos\cosf_-$ instead. For the half-width of an arc at contact we
need a lower bound. We use the secant on $[\cosf_-,\cosf_+]$ together with the
upper endpoint of the residual. When $\cosf_+=1$, extrapolation of the secant
beyond one gives a nonpositive value, which is still a valid lower bound. On a
short interval the constant $\arccos\cosf_+$ may be used.

\subsection{Intersections and integration}

Use trilinear interpolation weights on the eight corners of the box, indexed by
$n=1,\dots,8$. These weights are nonnegative and reproduce affine functions. Let
$H^+_n$ be the upper bound for the initial half-width at corner $n$, raised to
zero if it is negative, and let $H^-_n$ be the lower bound for a half-width at
contact. The interpolants of these values bound the true half-widths throughout
the box. Lift the initial arc to the real line and enlarge it to its interpolated
half-width about its true center. For each arc at contact choose one lift of its
phase relative to the initial arc, computed from a scalar product and a
determinant at the midpoint. Let $\phi_n$ be the affine approximation to this
relative phase at corner $n$, and let $\varepsilon_\phi$ be the sum of the two
phase errors \eqref{eq:errphase}.

\begin{lemma}\label{lem:intersection}
The length of the intersection of the enlarged initial arc with the arc at
contact is bounded below throughout the box by the trilinear interpolant of
\begin{equation}\label{eq:intersection}
  \min\bigl\{2H^+_n,\ 2H^-_n,\
  H^+_n+H^-_n-\abs{\phi_n}-\varepsilon_\phi\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
Two intervals with half-widths $H^+,H^-$ and centers at distance $\abs\phi$
intersect in length $\max\{0,\min\{2H^+,2H^-,H^++H^--\abs\phi\}\}$. The minimum
is a concave function of $(H^+,H^-,\phi)$, so at every point of the box it is at
least the interpolant of its corner values. If the interpolant is not positive
there is nothing to prove.
\end{proof}

Negative values of \eqref{eq:intersection} may be retained. For a fixed initial
arc the chosen lifts of the arcs at contact have disjoint interiors, because the
arcs on the circle do. Twice the enlarged initial half-width, minus the bounds
\eqref{eq:intersection} for any fixed subset of the arcs at contact, therefore
majorizes the loss from that initial disk. Since this holds for every subset, the
subset may be selected heuristically. Only after these subtractions have been
summed are negative corner values raised to zero.

Since the corner values are now nonnegative and $w$ is convex, $w$ may be
replaced by its chord in $y$. Let $w_-$ and $w_+$ be its values at the two ends
of the $y$-range of the subcell. The mean over the subcell of this chord times a
bilinear basis function in $(y,s)$ is $(2w_-+w_+)/12$ or $(w_-+2w_+)/12$,
according to the $y$-endpoint of the corner. For a subcell whose side is
$1/\nsub$ times the side of its cell, the resulting integrals are multiplied by
\begin{equation}\label{eq:factor}
  \frac{240\sqrt3\,\omega\,\rho_e}{256\cdot2\pi\,\nsub^2}.
\end{equation}
The contribution of each box to the bound for $\cD$ is thus linear on its
distance interval.

\subsection{Short distances}\label{subsec:short}

Let $0\le d\le10^{-4}$. A loss requires that the designated site is missed
initially while its partner at distance $d$ is covered. Slicing along the
displacement shows that the part of a unit disk outside a copy translated by $d$
has area at most $2d$. The difference of the projections of the two disks to
$\TT$ is contained in the projection of their planar difference, so this event
has probability at most $2d/(2\sqrt3)$. Since $\omega\le8$,
\begin{equation}\label{eq:short}
  \cD(d)\le\frac{240\cdot8\cdot10^{-4}}{\sqrt3}\qquad(0\le d\le10^{-4}).
\end{equation}
This includes the case of repeated sites, $d=0$.

\subsection{Adaptive subdivision}\label{subsec:adaptive}

The interval $[0,60]$ is divided into $600$ blocks of length $0.1$, with the
initial segment $[0,10^{-4}]$ treated by \eqref{eq:short}. The starting distance
steps, clipped at the ends of blocks, are $0.0005$ below $3$, $0.002$ from $3$
to $4$, $0.005$ from $4$ to $8$ and $0.0125$ above $8$. For each distance
interval a queue is initialized with one spatial box for each relevant disk,
cell and field. A refinement step removes a box and inserts its four children,
subtracting the stored endpoint values of the parent and adding those of the
children with upward rounding, so that the running sums remain upper bounds. A
wide distance interval may itself be split, in which case both parts are
processed from the beginning.

On the overlap of a distance interval with a radial interval, the upper bounds
for $\cD$ and for $\cR$ are both linear, and their sum is compared with $-3/64$
at the two ends of the overlap. The verifier also checks that the radial
intervals cover $[0,60]$ without gaps. Every real distance in $[0,60]$ is
therefore covered, including tangencies and points between radial knots. If the
refinement limit is reached or a queue is empty before the target is met, the
interval is recorded as unresolved and the verification fails. Each block has its
own output record, and only the maximum over all blocks certifies
\eqref{eq:certificate}.

\subsection{Outcome}\label{subsec:outcome16}

The certificate contains $80$ velocity fields, $275$ pairs of a cell and a field
with positive weight, $15$ nonzero values of $\zeta$ and four plane wave terms.
Both stages of the computation use the exact dyadic target $-3/64=-0.046875$.
The results are listed in Table~\ref{tab:outcome}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value\\
\midrule
\multicolumn{2}{@{}l}{\emph{Enclosure of $\cR$}}\\
Orbits of wave vectors with $0<\abs k\le176\pi$ & $7{,}139$\\
Terms $cJ_0(\kappa d)$ after grouping by frequency & $5{,}062$\\
Mass $\hal_0$ of $\cP$ (approximate) & $2.793341819$\\
Mass $\hbe_0$ of $\cQ$ (approximate) & $0.906670913$\\
Lower bound for all $\ell_k$ & $0.0151184$\\
Upper bound for $240\,\cE$ & $0.0508870$\\
Constant term in the enclosure of $\cR$ & $[-1.6223221,\,-1.6223219]$\\
Radial intervals & $24{,}900$\\
\midrule
\multicolumn{2}{@{}l}{\emph{Enclosure of $\cD+\cR$}}\\
Distance blocks & $600$\\
Distance intervals & $11{,}461$\\
Boxes & $180{,}717{,}100$\\
Largest upper bound for $\cD+\cR$ on $[0,60]$ & $-0.0468750681$\\
Distance interval on which it occurs & $0.3030\le d\le0.3035$\\
\bottomrule
\end{tabular}
\caption{Results of the interval computation for sixteen sites. Distances are in
units of the disk radius. Bounds are rounded outward for display.}
\label{tab:outcome}
\end{table}

All comparisons use the binary upper endpoints rather than the displayed
decimals. Refinement stops as soon as the target is reached, so the distance
interval in the last row need not contain a maximizer of $\cD+\cR$. This
completes the proof of Proposition~\ref{prop:certificate}, and with it the proof
of Theorem~\ref{thm:sixteen}, under the arithmetic assumptions of
Subsection~\ref{subsec:arithmetic}. Figure~\ref{fig:profile} displays the
numerical profile of $\cD+\cR$ across both the near field and the far tail.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_profile.pdf}
\caption{Numerical profile of $\cD(d)+\cR(d)$, computed from the Fourier
expansion over $84{,}228$ wave vectors and the $80$ velocity fields, in (a)~the
near field $0<d\le3.6$ and (b)~the far tail $4\le d\le60$. The dashed line is the
certified upper threshold $-3/64=-0.046875$. The curve is a numerical plot that
illustrates the certified bound and is not part of the proof.}
\label{fig:profile}
\end{figure}

\section{Reductions for seventeen sites}\label{sec:reductions}

We now turn to Theorem~\ref{thm:main}. By Theorem~\ref{thm:sixteen}, a
counterexample consists of exactly seventeen distinct points, and every proper
subset of it can be covered. In this section we show that all its pair distances
lie strictly between $0.0025$ and $29.4$.

\subsection{A weighted miss cap}

For $0<R\le1$ let $\chi_R$ be the indicator of the points of $\TT$ at distance at
least $R$ from $\Lambda$, so that $\chi_1=\chi$. The argument of
Lemma~\ref{lem:thirteen} gives only $M\le14$ for seventeen sites, and it does not
apply to radii below one. We replace it by a weighted average over translations.

\begin{lemma}[computer-assisted]\label{lem:cap}
\textup{(a)} If seventeen sites satisfy $M\ge1$ at every pose, then $M\le13$ at
every pose.

\textup{(b)} Let $R=799/800$. Suppose that one of sixteen sites is counted as
missed when it is at distance at least $R$ from the lattice, and the other
fifteen when they are at distance at least one. If the number $M$ of misses is at
least one at every pose, then $M\le13$ at every pose.
\end{lemma}

\begin{proof}
Let $\tw_j\ge0$ be weights on finitely many translations $\xi'_j\in\TT$, with sum
$\abs\tw$. They may be chosen separately in the two cases. Fix the rotation and
regard $M$ as a function of the translation $\xi$. Since $M\ge1$ everywhere and
$\chi\le\chi_R$,
\[
  M(\xi)\le M(\xi)+\sum_j\tw_jM(\xi+\xi'_j)-\abs\tw
  \le n\sup_{p\in\TT}\Bigl(\chi_R(p)+\sum_j\tw_j\chi_R(p+\xi'_j)\Bigr)-\abs\tw,
\]
where $n$ is the number of sites and $R=1$ in case (a). The weights are invariant
under the twelve lattice symmetries, so the supremum may be taken over the sector
$0\le\sqrt3\,y\le x\le1$ in lattice coordinates. An integer computation covers
this sector by squares in the coordinates $(x,\sqrt3y)$ and subdivides them
recursively. A term is dropped only if the translated square lies entirely
within distance $R$ of a single lattice point, and otherwise it is charged its
full weight. The resulting upper bounds for the right side are
\[
  \frac{16{,}799{,}054{,}509}{1{,}200{,}000{,}000}<14\quad\text{in case (a)},
  \qquad
  \frac{16{,}798{,}972{,}080}{1{,}200{,}000{,}000}<14\quad\text{in case (b)}.
\]
Since $M$ is an integer, $M\le13$.
\end{proof}

\subsection{Excluding a close pair}\label{subsec:marked}

\begin{proposition}[computer-assisted]\label{prop:closepair}
Seventeen points of which two are at distance at most $1/400$ can be covered by
pairwise disjoint open unit disks.
\end{proposition}

Replace the two close points by their midpoint, and call it the \emph{marked}
site. Each of the two points is at distance at most $1/800$ from the midpoint. By
the triangle inequality it suffices to cover the resulting sixteen sites in such
a way that the marked site is at distance less than $R=799/800=0.99875$ from the
center of a disk, while the other fifteen, called \emph{ordinary}, are covered in
the usual sense. Centers are still required to be at mutual distance at least
two. We prove that this is always possible.

Consider a counterexample to this statement with the smallest number of sites,
among sets of at most sixteen sites with at most one marked. By
Theorem~\ref{thm:sixteen} it contains a marked site, and the case of a single
site is trivial. The proof of Lemma~\ref{lem:diameter} applies and shows that the
diameter is at most $60$. Repeat an ordinary site if necessary to obtain sixteen
indices.

\paragraph{The analytic part.}
We use the data of Section~\ref{sec:operators}, but at the marked index we
replace
\[
  (\chi,\zeta,g)\quad\text{by}\quad(\chi_R,\ \zeta+\chi_R-\chi,\ g).
\]
All sums are formed with the functions belonging to each index. In particular $M$
counts the misses in the new sense, and $N=M-1$. The function $\eta=\chi-\zeta$
is unchanged, and therefore so is the singleton weight $\omega$, which vanishes
on the added annulus $R\le\dist(\cdot,\Lambda)<1$. By Lemma~\ref{lem:cap}(b) we
have $1\le M\le13$, and the proofs of Lemmas~\ref{lem:YZ} and~\ref{lem:identity}
and of Proposition~\ref{prop:square} apply without change.

The replacement adds the following increments to the reduced coefficients at
$k\ne0$ of the marked index:
\begin{equation}\label{eq:increments}
\begin{gathered}
  \Delta\chi_k=-\frac{\pi R\,J_1(R\abs k)}{\sqrt3\,\abs k}-\widehat\chi_k,\qquad
  \Delta X_k=2\Delta\chi_k,\\
  \Delta\Gamma_k=\Delta X_k+\Delta\chi_k\sum_{j=1}^{324}\gamma_{j-1}\hA_j(k)
  +\hbe_k\Bigl(\Delta X_k-\frac{\Delta\chi_k}{12}\Bigr).
\end{gathered}
\end{equation}
The coefficient of $G$ does not change. Expanding the quadratic form, we see that
the coefficient $c_k$ of each ordered pair containing the marked index increases
by
\begin{equation}\label{eq:crossincrement}
  \Delta c_k=\frac{\Gamma^*_k\,\Delta\Gamma_k}{\ell_k}
  -\Delta X_k\bigl(X^*_k+\widehat g_k\bigr),
\end{equation}
and that the diagonal coefficient of the marked index increases by
$2\Delta c_k+(\Delta\Gamma_k)^2/\ell_k-(\Delta X_k)^2$. At $k=0$ the same
formulas hold with $\Delta\chi_0=\pi(1-R^2)/(2\sqrt3)$ and with all shift
multipliers equal to one. The total change of the constant term is therefore
\begin{equation}\label{eq:DeltaR}
\begin{split}
  \Delta_R={}&\frac{(2\bar\Gamma+\Delta\Gamma_0)\Delta\Gamma_0}{\ell_0}
  -\Delta X_0\bigl(2\bar X+\Delta X_0+2\bar G\bigr)\\
  &+\sum_{k\ne0}\Bigl(2\Delta c_k+\frac{(\Delta\Gamma_k)^2}{\ell_k}
  -(\Delta X_k)^2\Bigr).
\end{split}
\end{equation}
For $\abs k>2\pi\nband$ we have $\Delta\Gamma_k=\Delta X_k$,
$\Gamma^*_k=X^*_k+\widehat g_k$ and $\ell_k=1$, so all increments cancel. The sum
in \eqref{eq:DeltaR} is finite, and the tail estimate \eqref{eq:tailbound} is
unaffected.

\paragraph{The geometric part.}
Of the $240$ ordered pairs of indices, $210$ are ordinary and $30$ contain the
marked index. Write $\Av_{\mathrm{ord}}$ and $\Av_{\mathrm{mix}}$ for the
averages over the two classes. Let $\cR_{\mathrm{mix}}$ be obtained from $\cR$ by
replacing $c_k$ by $c_k+\Delta c_k$ in the Bessel terms of \eqref{eq:R} only. Let
$\cD_{\mathrm{mix}}$ be defined as in \eqref{eq:D}, with the factor $240$
replaced by $120$ and $\loss_e$ replaced by the sum of two loss functions. In the
first the root is marked, so that contact occurs at distance $R$, and the partner
is ordinary. In the second the root is ordinary, and the partner is marked, so
that it counts as covered, both initially and at contact, only at distance less
than $R$ from a center.

For a marked root the contact equation is $\abs{p-tv_0}=R$, and since
$p\cdot v_0\ge\max\{\sqrt3/3,\,1-2y\}$ and $\abs p^2-1\le(1-2y)^2/3$ by the proof
of Lemma~\ref{lem:contact}, its discriminant is at least
$\frac5{27}-\frac43(1-R^2)>0$ and its smaller root satisfies
$\tau\le\frac13+\sqrt3\,(1-R^2)<\frac{42}{95}$, so that the crossing is again
inward and Lemma~\ref{lem:packing} still applies slightly beyond contact.

As in Proposition~\ref{prop:repair}, if all partners remained covered at contact,
a slightly later time would give a cover. Since $\omega$ vanishes on the annulus,
both integrals are over the ordinary miss sector. We conclude that
\begin{equation}\label{eq:mixed}
  0\le\tfrac78\Av_{\mathrm{ord}}[\cD+\cR]
  +\tfrac18\Av_{\mathrm{mix}}[\cD_{\mathrm{mix}}+\cR_{\mathrm{mix}}]+\Delta_R .
\end{equation}

\paragraph{The interval computation.}
The estimates of Section~\ref{sec:enclosures} apply with three changes. In the
contact equation the number $1$ is replaced by the square of the threshold of the
root, and the origin disk at contact has offset of length equal to that
threshold. In \eqref{eq:arccos} and \eqref{eq:residual} the unit squared radius is
replaced by the square of the threshold of the partner. Finally, when the root is
marked, the origin disk at contact may cover more than a semicircle about the
root. In that case we use only the part of this arc within angle $\pi/2$ of its
center, which underestimates the covered set and is safe. The bound
\eqref{eq:short} still holds, because a root of positive weight is an ordinary
miss and an initially covered partner is covered in the ordinary sense.

The computation gives $\Delta_R<0.022621068$ and
\begin{equation}\label{eq:mixedcertificate}
  \cD_{\mathrm{mix}}(d)+\cR_{\mathrm{mix}}(d)
  +7\Bigl(-\frac3{64}\Bigr)+8\Delta_R<0
  \qquad\text{for all }0\le d\le60 .
\end{equation}
It uses $11{,}461$ distance intervals and $288{,}667{,}800$ evaluations of
spatial boxes, and the largest upper bound for the left side is below
$-8.05\cdot10^{-6}$. Refinement stops at the first negative bound, so this number
does not measure the true slack.

\begin{proof}[Proof of Proposition~\ref{prop:closepair}]
Multiply \eqref{eq:mixed} by eight and use
$\Av_{\mathrm{ord}}[\cD+\cR]<-3/64$ from Proposition~\ref{prop:certificate}. The
right side is then less than the average of the left side of
\eqref{eq:mixedcertificate}, which is negative. This is a contradiction.
\end{proof}

This proof uses the inequality \eqref{eq:certificate} itself and not only its
consequence, Theorem~\ref{thm:sixteen}.

\subsection{Excluding a large diameter}\label{subsec:strip}

\begin{proposition}[computer-assisted]\label{prop:largediameter}
A set of seventeen points of diameter at least $29.4$ can be covered by pairwise
disjoint open unit disks.
\end{proposition}

The computer is used here only for the eight numerical bounds
\eqref{eq:projection} below and through Theorem~\ref{thm:sixteen}. The letters
$k$, $b_k$, $r_1$, $r_2$, $y_i$ and $z_i$ have a local meaning in this
subsection.

Suppose that seventeen points form a counterexample. Fix a direction, translate
the set, and let
\[
  0=x_0\le x_1\le\dots\le x_{16}
\]
be the sorted projections of the points to a line in this direction. We refer to
the point with projection $x_i$ as site $i$ and put $y_i=x_i-2i$.

\begin{lemma}\label{lem:prefix}
We have $y_{16}\le y_i\le0$ for all $i$. Moreover, for every $i<16$ and every
sufficiently small $\epsilon>0$, the sites $0,\dots,i$ have a cover whose centers
all project to values at most $2i-1+\epsilon$.
\end{lemma}

\begin{proof}
We prove the second assertion and $x_i\le2i$ by induction. For $i=0$ take one
center displaced from the site by $-1+\epsilon$ along the direction. Let $i\ge1$
and suppose that the sites $0,\dots,i-1$ have a cover with centers projecting to
at most $2i-3+\epsilon$. If $x_i>2i$, cover the sites $i,\dots,16$ by
Theorem~\ref{thm:sixteen} and discard unused disks. The remaining centers project
to values greater than $x_i-1$, hence for small $\epsilon$ they are at distance
at least two from the centers of the first cover. This would cover the whole set.
Thus $x_i\le2i$, also for $i=16$. For $i<16$, if $x_i\le2i-2$, then
Theorem~\ref{thm:sixteen} gives a cover of the sites $0,\dots,i$ with centers
projecting to values less than $x_i+1\le2i-1$. If $x_i>2i-2$, add to the cover of
the first $i$ sites one center with projection $2i-1+\epsilon$ and the same
transverse coordinate as site $i$. For small $\epsilon$ it covers site $i$ and is
at distance at least two from the earlier centers. This completes the induction,
and $y_i\le0$. Reversing the direction gives $x_{16}-x_i\le2(16-i)$, which is
$y_i\ge y_{16}$.
\end{proof}

Reversing the direction also gives covers of the sites $j+1,\dots,16$ whose
centers project to values at least $2j+3+y_{16}-\epsilon$.

\begin{proof}[Proof of Proposition~\ref{prop:largediameter}]
Choose the direction of a diameter and suppose that $x_{16}\ge29.4$. Then
$y_{16}\ge-2.6$, so all $y_i$ lie in $[-2.6,0]$. We first claim that there are
indices $i<j$ with
\begin{equation}\label{eq:violating}
  y_i-y_j\ge1.5+0.112\,(j-i).
\end{equation}
Otherwise put $z_i=\max_{i'\le i}\bigl(x_{i'}-0.75+1.888\,(i-i')\bigr)$. The
failure of \eqref{eq:violating} means that $x_i-0.75\le z_i\le x_i+0.75$, and
$z_{i+1}-z_i\ge1.888$ by construction. Give site $i$ a center with projection
$z_i$ and with transverse coordinate differing from that of site $i$ by
$\pm0.661$, the sign being chosen so that the transverse distance from the
previous center is at least $0.661$. Since $0.75^2+0.661^2<1$, every site is
covered. Consecutive centers are at distance at least two because
$1.888^2+0.661^2>4$, and other pairs are separated in projection by more than two.
This is a cover, a contradiction.

Among the pairs satisfying \eqref{eq:violating} choose one with the smallest
$k=j-i$. Since $y_i-y_j\le2.6$, we have $1\le k\le9$. Put
\[
  r_1=1+y_i,\qquad r_2=1+y_{16}-y_j,\qquad b_k=0.112\,k-0.1 .
\]
Then $r_1,r_2\le1$ and $r_1+r_2\ge2+1.5+0.112k-2.6=1+b_k$, so that
$r_1,r_2\ge b_k>0$. It suffices to cover the sites $i,\dots,j$ by disjoint disks
whose centers project into the open interval $(x_i-r_1,\,x_j+r_2)$. Indeed, the
endpoints of this interval are $2i-1$ and $2j+1+y_{16}$. After unused disks are
discarded, finitely many centers remain, and Lemma~\ref{lem:prefix} with a
sufficiently small $\epsilon$ provides covers of the sites before $i$ and after
$j$ whose centers are at distance at least two from these and from each other.

If $k=1$, then $x_j-x_i\le2-1.612=0.388$. Take disks with centers of projection
$x_i$ and transverse spacing two, shifted by a uniform random amount. The
expected number of the two sites that are missed is at most
$2\bigl(1-\sqrt{1-0.388^2}\bigr)<1$, so some shift covers both.

Let $2\le k\le9$. Place the triangular lattice at a uniformly random translation
and discard the centers outside the strip. For $u\ge0$ let
\[
  \segm(u)=\frac{\arccos u-u\sqrt{1-u^2}}{2\sqrt3}\quad(u\le1),\qquad
  \segm(u)=0\quad(u\ge1),
\]
which is the area of a circular segment at distance $u$ from the center, divided
by the covolume of $\Lambda$. The disks of the lattice are disjoint, so the
probability that a site is missed is $q$ plus the values of $\segm$ at its
distances from the two edges of the strip. By minimality of $k$, the sites $i+1$
and $j-1$ are farther than $r_1+0.388$ and $r_2+0.388$ from the corresponding
edges. A site at least two steps from $i$ is at least $4-2.6>1$ beyond it, and
similarly for $j$, so it loses nothing at that edge. The expected number of
missed sites is therefore at most
\[
  (k+1)q+\cK(r_1)+\cK(r_2),\qquad \cK(u)=\segm(u)+\segm(u+0.388).
\]
Since $\segm'(u)=-\sqrt{1-u^2}/\sqrt3$ for $u<1$, the function $\cK$ is
decreasing and convex. Its sum over $r_1,r_2$, under the constraints
$r_1,r_2\le1$ and $r_1+r_2\ge1+b_k$, is largest when $\{r_1,r_2\}=\{b_k,1\}$, and
$\cK(1)=0$. Evaluation in interval arithmetic gives
\begin{equation}\label{eq:projection}
  (k+1)q+\cK(b_k)<0.946\qquad(k=2,\dots,9).
\end{equation}
The largest of these eight numbers occurs for $k=9$ and is approximately
$0.945981$. Hence some translation misses none of the sites $i,\dots,j$. In all
cases the seventeen points are covered, a contradiction.
\end{proof}

By Propositions~\ref{prop:closepair} and~\ref{prop:largediameter}, a
counterexample to Theorem~\ref{thm:main} has all its pair distances in the open
interval from $0.0025$ to $29.4$. The side lengths of each of its triangles lie
in the cube $[0.0025,29.4]^3$. The computation below also treats the boundary of
this domain.

\section{A triangle inequality for seventeen sites}\label{sec:triangle}

For the rest of the proof let $a_1,\dots,a_{17}$ be a counterexample to
Theorem~\ref{thm:main}, with $d_{ii'}\in[0.0025,29.4]$ for $i\ne i'$. Poses, the
positions $p_i$, the functions $\chi$, $\chi_\circ$ and the number $q$ are as in
Section~\ref{sec:inequality}. Now
\[
  M=\sum_{i=1}^{17}\chi(p_i),\qquad N=M-1,\qquad S=\one_{\{M=1\}},\qquad
  \EE M=\mu_{17}=17q ,
\]
and $\Sigma_f$ is a sum over seventeen sites. By Lemma~\ref{lem:cap}(a),
$1\le M\le13$ at every pose. Let
\[
  \Av_2[f]=\frac1{272}\sum_{i\ne i'}f(d_{ii'}),\qquad
  \Av_3[f]=\frac1{4080}\sum_{(i,i',i'')}f(d_{ii'},d_{ii''},d_{i'i''})
\]
be the averages over the $17\cdot16=272$ ordered pairs and the
$17\cdot16\cdot15=4080$ ordered triples of distinct indices.

\subsection{Counting lost partners}\label{subsec:counting}

Let site $i$ be missed. As in the proof of Proposition~\ref{prop:repair}, fold
its position to a point $p$ of the miss sector, which we call the \emph{root},
and carry the other sites along by the same isometry. For a velocity field $e$
let $\Loss_e$ be the number of partners that are covered initially and missed at
contact, that is, the sum of $\lost_e(p,\bx)$ over the sixteen displacements
$\bx$ from the root to its partners. Clearly
\begin{equation}\label{eq:lossrange}
  0\le\Loss_e\le17-M,\qquad\text{and}\qquad \Loss_e\ge1\ \text{ if }M=1 .
\end{equation}
The second statement is the repair argument of Proposition~\ref{prop:repair}. For
$M\ge2$ we use only the trivial range.

The certificate contains six lists, indexed by $\iota=1,\dots,6$, with weights
$\Theta_\iota$ whose sum is exactly one. Each list selects one velocity field in
each of the $256$ cells. It also has three coefficients, which belong to the list
and do not depend on the cell. The six lists together use $110$ distinct velocity
fields, which we call the \emph{active} velocity fields.

The active fields have the form described in Subsection~\ref{subsec:fields},
with projections in multiples of $1/720$. They satisfy \eqref{eq:monotone} and
\eqref{eq:origin}, so that Lemma~\ref{lem:contact} applies. For every cell and
every field used in it, the verifier encloses the contact time on the whole cell
as in Subsection~\ref{subsec:contactbox} and checks that all disks move by less
than $0.7$ before contact. By Lemma~\ref{lem:packing} the disks stay disjoint
until slightly after contact.

Lists $1$ and $2$ are attached to two operator certificates. Each of these
consists of data $b,\gamma_j,g,\zeta,\alpha_j,\beta_j$ as in
Section~\ref{sec:operators}, now with $\abs g\le2.5$. Let $\omega_\iota$ be the
corresponding singleton weight \eqref{eq:omega}, and put
\begin{equation}\label{eq:normalization}
  \Omega_\iota=\frac1q\int\omega_\iota\dd\fm\quad(\iota=1,2),\qquad
  \omega_*=\sum_{\iota=1}^2\frac{\Theta_\iota}{\Omega_\iota}\,\omega_\iota .
\end{equation}
The verifier checks that $\Theta_\iota>0$ for $\iota=1,\dots,6$ and that
$\Omega_1,\Omega_2>0$, so that the factors $\Theta_\iota/\Omega_\iota$ are defined
and positive.

The three coefficients of list $\iota$ are multiplied by $\Theta_\iota$ and, for
$\iota=1,2$, also by $\omega_\iota/\Omega_\iota$. Then the coefficients of all
lists that select the same field in the same cell are added. The result is, for
each cell, a finite set of fields $e$ with coefficients $A_e,B_e,C_e$. As
functions of the root these are constant on cells. There are $410$ pairs of a
cell and a field, and the verifier checks for all of them that
\begin{equation}\label{eq:signdefinite}
  A_e\ge0,\qquad B_e\le0,\qquad C_e\le0 .
\end{equation}
Define the \emph{motion functional}
\begin{equation}\label{eq:Upsilon}
  \Upsilon=\sum_{i\,:\,\chi(p_i)=1}\ \sum_e
  \bigl(A_e\Loss_e+B_e\Loss_e(\Loss_e-1)+C_e\Loss_eN\bigr),
\end{equation}
where the coefficients and the loss counts are those of the root $i$.

\subsection{The pose inequality}

Let
\begin{equation}\label{eq:countconstants}
\begin{aligned}
  \fc_0&=\phantom{-}2.559763731, & \fc_1&=-1.672961227,\\
  \fc_2&=\phantom{-}0.290410516, & \fc_3&=-0.019546916,
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:paircorrections}
  \bigl(\fu(d),\fv(d)\bigr)=
  \begin{cases}
  (-0.014,\ 0.0014), & d<0.1,\\
  (0,\ 0), & 0.1\le d<0.2,\\
  (0.102537463,\ -0.016375571), & d\ge0.2 .
  \end{cases}
\end{equation}
These numbers are part of the certificate, and nothing about their origin is used
in the proof.

The next proposition bounds the motion functional from below by a polynomial in
the number of misses, corrected according to the distances between missed sites.
For $M=1$ its content is the repair argument, which forces $\Loss_e\ge1$ for every
field, while for $M\ge2$ only the trivial range of $\Loss_e$ is used and the
inequality charges the pairs and triples of simultaneously missed sites.

\begin{proposition}[computer-assisted]\label{prop:pose}
For almost every pose,
\begin{equation}\tag{I}\label{eq:pose}
  \Upsilon-S\,\Sigma_{\omega_*}\ \ge\ \fc_0+\fc_1M
  +\sum_{\substack{i\ne i'\\ \chi(p_i)=\chi(p_{i'})=1}}
  \Bigl(\fc_2+\fu(d_{ii'})+(M-2)\bigl(\fc_3+\fv(d_{ii'})\bigr)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Outside a null set of poses, every missed site has a unique folded position, and
this position lies in the interior of a cell. For a given value of $M$, the left
side is a sum of $M$ contributions, one for each missed site. Each contribution
is at least the minimum, over the $256$ cells, of the sum over $e$ of the minima
of the individual motion terms over the integers allowed by \eqref{eq:lossrange},
reduced by the value of $\omega_*$ on the cell when $M=1$. On the right there are
$M(M-1)$ ordered pairs, and the sum is at most its value when all of them belong
to that one of the three distance ranges for which the summand is largest. It
therefore suffices to test every cell, every $M\in\{1,\dots,13\}$ and every
distance range. These are $256\cdot13\cdot3=9{,}984$ inequalities. They are
checked in integer arithmetic in units of $10^{-9}$, after every term on the left
has been rounded down. All of them hold, and the smallest surplus is $262{,}683$
units.
\end{proof}

By \eqref{eq:signdefinite} the only motion terms with positive coefficients are
the terms $A_e\Loss_e$, which are linear in the loss count and whose expectation
depends on single distances. This is the sign-definite condition of
Subsection~\ref{subsec:overview17}.

\subsection{The function of one distance}

For each of the two operator certificates we repeat Sections~\ref{sec:inequality}
and~\ref{sec:operators} for seventeen sites. The number of sites entered there
only through $M\le13$, through the means \eqref{eq:means}, and through the
constants $16$ and $240$ in \eqref{eq:charactersum}. Lemma~\ref{lem:cap}(a)
provides the first, and the denominator $12$ in the definition of $Z$ is
unchanged. We omit the plane wave function $\Psi$. For $\iota=1,2$ this gives
\begin{equation}\label{eq:R17}
  \cR_\iota(d)=\frac{\bar\Gamma^2}{\ell_0}-\bar X^2-2\bar X\bar G
  +\sum_{k\in\Lambda^*\setminus\{0\}}c_k\bigl(17+272J_0(\abs kd)\bigr),
\end{equation}
where $c_k$ is given by \eqref{eq:reduced} and \eqref{eq:ck} with the data of the
operator $\iota$, and
\begin{equation}\label{eq:means17}
\begin{gathered}
  \bar G=17\bar g-b,\qquad \bar X=\mu_{17}-2+17\bar\zeta,\qquad
  \bar Z=\bar X+1-\frac{\mu_{17}-1}{12},\\
  \bar F=(\mu_{17}-1)\sum_{j=1}^{324}\gamma_{j-1}
  +\frac{17\pi}{144\cdot2\sqrt3}\sum_{j=0}^{324}\gamma_{324+j},\qquad
  \bar\Gamma=\bar G+\bar X+\bar F+\hbe_0\bar Z .
\end{gathered}
\end{equation}
Put
\begin{equation}\label{eq:O}
  \cO(d)=\sum_{\iota=1}^2\frac{\Theta_\iota}{\Omega_\iota}\,\cR_\iota(d).
\end{equation}
Proposition~\ref{prop:radial}, multiplied by the positive number
$\Theta_\iota/\Omega_\iota$ and summed over $\iota$, becomes
\begin{equation}\label{eq:Obound}
  \Av_2[\cO]\ge-\EE\bigl[S\,\Sigma_{\omega_*}\bigr].
\end{equation}

For a function of the root $p$ and of one or two partner displacements, let
$\II[\,\cdot\,]$ denote its integral over the miss sector with respect to $\fm$
and its average over the directions of the displacements, as specified in each
case. For a uniformly distributed direction of a vector $\bx$ of length $d$, let
\begin{equation}\label{eq:H2Y}
\begin{gathered}
  \cH_2(d)=272\,\II\bigl[\chi(p+\bx)\bigr],\\
  \cY(d)=\cO(d)+272\,\II\Bigl[\sum_eA_e\lost_e(p,\bx)\Bigr]
  -\bigl(\fc_2+\fu(d)\bigr)\cH_2(d).
\end{gathered}
\end{equation}
The script letter $\cY$ always denotes this function of one distance. It is not
related to the observable $Y$ of \eqref{eq:XYZ}, which is a function of the pose
and does not occur explicitly in the rest of the paper.

\subsection{Triangle normalization}

Consider a triangle with side lengths $d_1,d_2,d_3$, possibly degenerate, and the
vertex at which the sides $d_1$ and $d_2$ meet. Let
$\vartheta(d_1,d_2;d_3)\in[0,\pi]$ be the angle there, so that
\[
  \cos\vartheta(d_1,d_2;d_3)=\frac{d_1^2+d_2^2-d_3^2}{2d_1d_2}.
\]
Let $\bx$ have length $d_1$ and uniform direction, and let $\bx'$ have length
$d_2$ and form with $\bx$ the angle $\pm\vartheta(d_1,d_2;d_3)$, both signs being
equally likely. Define
\begin{equation}\label{eq:H3J}
\begin{aligned}
  \cH_3(d_1,d_2,d_3)&=4080\,\II\bigl[\chi(p+\bx)\chi(p+\bx')\bigr],\\
  \cJ(d_1,d_2;d_3)&=4080\,\II\Bigl[\sum_e\Bigl(B_e\lost_e(p,\bx)\lost_e(p,\bx')\\
  &\qquad+\frac{C_e}2\bigl(\lost_e(p,\bx)\chi(p+\bx')
  +\chi(p+\bx)\lost_e(p,\bx')\bigr)\Bigr)\Bigr].
\end{aligned}
\end{equation}
By translation invariance of the lattice, $\cH_3$ does not depend on the choice
of the vertex. The function $\cJ$ does, and $\cJ\le0$ by \eqref{eq:signdefinite}.

\begin{proposition}\label{prop:triangle}
Let
\begin{equation}\tag{II}\label{eq:triangle}
\begin{split}
  \cF_0(d_1,d_2,d_3)={}&-\fc_0-\mu_{17}\fc_1+\frac13\sum_{j=1}^3\cY(d_j)
  +\Bigl(-\fc_3-\frac13\sum_{j=1}^3\fv(d_j)\Bigr)\cH_3(d_1,d_2,d_3)\\
  &+\frac13\bigl(\cJ(d_1,d_2;d_3)+\cJ(d_1,d_3;d_2)+\cJ(d_2,d_3;d_1)\bigr).
\end{split}
\end{equation}
Then $\Av_3[\cF_0]\ge0$, and the coefficient of $\cH_3$ is positive.
\end{proposition}

\begin{proof}
We take expectations in \eqref{eq:pose}. The folding isometry of a root depends
only on its torus position, which is independent of the rotation. Given the root,
the direction to one partner is therefore uniform. The directions to two partners
have a fixed difference up to sign. The twelve symmetry copies of the sector
contain each orientation equally often, so the two signs are equally likely. The
expectation of $\sum_i\sum_eA_e\Loss_e$ is thus
$\Av_2\bigl[272\,\II[\sum_eA_e\lost_e]\bigr]$. The number $\Loss_e(\Loss_e-1)$
counts ordered pairs of distinct lost partners. The product $\Loss_eN$ counts
ordered pairs consisting of a lost partner and a missed partner. These are
distinct, since a lost partner is initially covered. Symmetrizing in the two
partners, we find that the terms with $B_e$ and $C_e$ have expectation
$\Av_3[\cJ(d_{ii'},d_{ii''};d_{i'i''})]$, where $i$ is the root. Averaging over
the three choices of the root replaces this by one third of the sum over the
vertices.

On the right side, the terms with $\fc_2+\fu$ have expectation
$\Av_2[(\fc_2+\fu)\cH_2]$. For an ordered pair of missed sites, $M-2$ is the
number of other missed sites, so the terms with $\fc_3+\fv$ have expectation
$\Av_3[(\fc_3+\fv(d_{ii'}))\cH_3]$, and by symmetry $\fv(d_{ii'})$ may be
replaced by the mean of $\fv$ over the three sides. The expectation of $M$ is
$\mu_{17}$. Finally \eqref{eq:Obound} bounds the expectation of
$-S\,\Sigma_{\omega_*}$ from above by $\Av_2[\cO]$. Since a pair chosen from a
uniform ordered triple is a uniform ordered pair, $\Av_2[f]$ is the average over
triples of $\frac13\sum_jf(d_j)$. Collecting terms gives $\Av_3[\cF_0]\ge0$. The
positivity of the coefficient follows from \eqref{eq:countconstants} and
\eqref{eq:paircorrections}, since $\fv\le0.0014$.
\end{proof}

\subsection{Star squares}

A \emph{star} consists of a weight $\varrho>0$, an order $n\in\{0,1,\dots,12\}$
and a continuous piecewise linear real function $f$ of the distance. For every
point set,
\begin{equation}\label{eq:star}
  \frac{\varrho}{272}\sum_{i=1}^{17}\Bigl|\sum_{i'\ne i}f(d_{ii'})\,
  \ee^{\ii n\arg(a_{i'}-a_i)}\Bigr|^2\ge0 .
\end{equation}

\begin{lemma}\label{lem:star}
The left side of \eqref{eq:star} is the average $\Av_3$ of
\begin{equation}\label{eq:startriangle}
  \frac{\varrho}3\sum_{j=1}^3f(d_j)^2
  +5\varrho\sum f(d_1)f(d_2)\cos\bigl(n\,\vartheta(d_1,d_2;d_3)\bigr),
\end{equation}
where the second sum is over the three vertices, that is, over the three
partitions of the sides into an incident pair and an opposite side.
\end{lemma}

\begin{proof}
The diagonal terms $i'=i''$ in the expansion of the square contribute
$\varrho\Av_2[f^2]$, which is the average over triples of the first sum. The
terms with $i'\ne i''$ contribute $\varrho/272$ times a sum over $4080$ ordered
triples, that is, $15\varrho$ times an average over triples. Averaging over the
choice of the vertex gives the factor $5\varrho$ at each vertex.
\end{proof}

The certificate uses $633$ stars. All their functions $f$ are linear between
consecutive points of a common set of $51$ knots.

\subsection{Anchors}\label{subsec:anchors}

An \emph{anchor} describes placements that cover two sites with certainty. It
consists of an interval $[d_{\mathrm L},d_{\mathrm R})$ of base lengths, points
$P_1(d)$ and $P_2(d)$ of the plane at distance $d$ from each other, a radius
$\ra\in(0,1)$ and a weight $\varrho>0$. The point $P_1(d)$ is an affine function
of $d$, and the unit vector $\bu$ in the direction of $P_2(d)-P_1(d)$ is constant.
For every $d\in[d_{\mathrm L},d_{\mathrm R})$ both points are at distance strictly
less than $1-\ra$ from points of $\Lambda$. This is verified on $400$ closed
subintervals of the base interval. If both points are translated by a common
vector of length less than $\ra$, they remain covered. Let
\[
  \widetilde\chi(p)=\frac1{\pi\ra^2}\int_{\abs{\mathbf t}<\ra}\chi(p+\mathbf t)
  \dd\mathbf t
\]
be the average of the miss indicator over the disk of radius $\ra$ about $p$.

Let $d_1$ be the length of an \emph{active} base, that is, $d_1$ lies in the base
interval, and let $d_2,d_3$ be the other two sides. If the base is placed on the
segment from $P_1(d_1)$ to $P_2(d_1)$, the four choices of the order of its
endpoints and of a reflection put the third point at the positions
\begin{equation}\label{eq:anchorpositions}
\begin{gathered}
  \frac{P_1+P_2}2\pm x_\parallel\,\bu\pm x_\perp\,\bu^\perp,\qquad
  x_\parallel=\frac{d_2^2-d_3^2}{2d_1},\\
  x_\perp=\frac{\sqrt{(d_1+d_2+d_3)(d_2+d_3-d_1)(d_1+d_2-d_3)(d_1+d_3-d_2)}}
  {2d_1}.
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:anchor}
Let $\widetilde\chi_{\mathrm{av}}(d_1;d_2,d_3)$ be the average of
$\widetilde\chi$ over the four positions \eqref{eq:anchorpositions}. Then the
function
\begin{equation}\label{eq:anchor}
  \frac{\varrho}3\sum\bigl(15\,\widetilde\chi_{\mathrm{av}}(d_1;d_2,d_3)-1\bigr),
\end{equation}
in which the sum is over the active bases of the triangle, has nonnegative
average over the triangles of a counterexample. Moreover $\widetilde\chi$ is
Lipschitz continuous with constant $2/(\pi\ra)$.
\end{lemma}

\begin{proof}
Fix an ordered pair of sites with active distance. Place it isometrically on
$P_1,P_2$ with either choice of reflection, and translate by a uniform vector of
length less than $\ra$. Both sites are covered by disks centered at $\Lambda$.
Since the seventeen sites cannot be covered, at least one of the other fifteen is
missed. The sum over these fifteen sites of the probabilities of a miss is
therefore at least one. Averaging over the two reflections and the two orders of
the base shows that $15\widetilde\chi_{\mathrm{av}}-1$ has nonnegative average
over the third site, and the first claim follows.

For the second claim, let two disks of radius $\ra$ be translates by a vector of
length $\delta$. Slicing parallel to this vector shows that the part of one disk
outside the other has area at most $2\ra\delta$. This bounds the change of the
integral of any indicator function. Division by $\pi\ra^2$ gives the constant.
\end{proof}

The certificate contains $48$ anchors.

\subsection{The certified inequality and the proof of Theorem~\ref{thm:main}}

Let $\cF(d_1,d_2,d_3)$ be the sum of $\cF_0(d_1,d_2,d_3)$, of the functions
\eqref{eq:startriangle} for the $633$ stars, and of the functions
\eqref{eq:anchor} for the $48$ anchors. By Proposition~\ref{prop:triangle},
\eqref{eq:star} and Lemmas~\ref{lem:star} and~\ref{lem:anchor},
\begin{equation}\label{eq:final17}
  \Av_3[\cF]\ge0 .
\end{equation}

\begin{proposition}[computer-assisted]\label{prop:certificate17}
We have $\cF(d_1,d_2,d_3)<0$ for all $d_1,d_2,d_3\in[0.0025,29.4]$ that are the
side lengths of a possibly degenerate triangle.
\end{proposition}

The verification is the subject of Section~\ref{sec:verification}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that the theorem is false. By Theorem~\ref{thm:sixteen} a counterexample
has exactly seventeen points, and by Propositions~\ref{prop:closepair}
and~\ref{prop:largediameter} its pair distances lie in $[0.0025,29.4]$. Then
$\Av_3[\cF]<0$ by Proposition~\ref{prop:certificate17}, which
contradicts~\eqref{eq:final17}. Hence $\sigma\ge17$.
\end{proof}

\section{Interval verification, audits and formalization}
\label{sec:verification}

\subsection{Arithmetic model}\label{subsec:arithmetic}

The verifiers assume IEEE~754 binary64 arithmetic with gradual underflow,
rounding to nearest, and correctly rounded basic operations and square roots.
They are compiled without fast-math options or contraction, and with assertions
enabled. After every inexact basic operation the result is rounded outward to
the adjacent representable number. The normal build does this by stepping the
binary64 bit pattern, with zero handled separately, and the audit build uses
\texttt{std::nextafter}. Negation, exactly representable integer conversions,
comparisons and exact doublings need no padding. Squares of intervals are
computed from the bounds on absolute values, and the lower endpoint of a square
root may be clipped at zero when the argument is known to be nonnegative. Every
denominator that is used has a certified strictly positive lower bound. In the one
place where a denominator can vanish, the quotient is not formed
(Subsection~\ref{subsec:sweep}). Ordinary floating-point arithmetic is used only
for choices that do not affect validity, such as the integer in an argument
reduction, the subsets of arcs in Section~\ref{sec:enclosures}, and the order of
refinement.

The constant $\pi$ is enclosed by Machin's identity
$\pi=16\arctan\frac15-4\arctan\frac1{239}$. On the arguments that occur, the
arctangent series through degree $31$ has remainder at most
$0.42^{33}/33<10^{-13}$. Phases are computed from a dominant coordinate, a
quadrant adjustment and the half-angle formula. Cosines of multiples of
$\pi/128$ use the even series through degree $32$ on $[-3.15,3.15]$, with
remainder at most $3.15^{34}/34!<10^{-19}$. For other arguments a multiple of
$\pi/128$ is subtracted in interval arithmetic and the reduced argument is
checked to be below $0.013$ in absolute value. The polynomials of degree six for
the cosine and seven for the sine then have combined remainder at most
$0.013^8/8!+0.013^9/9!<10^{-19}$. The binary64 padding constants used by the
verifiers exceed these bounds.

The input integers are small enough to be converted exactly before scaling. In
the computation for sixteen sites, subdivision doubles the spatial resolution up
to $\nsub=8192$ with indices below $16\nsub$, so the index formulas and
$\nsub^2$ fit in signed $32$-bit integers. Distance endpoints are integers in
units of $10^{-6}$. Sums of weights and box counts use $64$-bit integers. The
integer sums of the angular sweep in Subsection~\ref{subsec:sweep} are bounded a
priori by $60\cdot2^{22}\cdot24\cdot10^9<2^{63}$, and the volume counter of
Subsection~\ref{subsec:exhaustion} uses $128$-bit integers.

\subsection{Radial envelopes for seventeen sites}\label{subsec:radial17}

On each of $9{,}691$ consecutive distance intervals the verifier produces a
linear function that bounds $\cY$ from above. It is the sum of three parts.

The part $\cO$ is enclosed as in Section~\ref{sec:enclosures}. The $7{,}139$
nonzero orbits with $\abs k\le176\pi$ give $5{,}058$ distinct frequencies. Every
$\ell_k$ in this range, and $\ell_0$, has a positive lower bound for both
operators. If $\cE_\iota$ is the tail energy \eqref{eq:tail} of the operator
$\iota$, the omitted terms contribute the constant $17\cE_\iota$ and at most
$272\,\cE_\iota\min\{1,\env(176\pi d_-)\}$, both multiplied by
$\Theta_\iota/\Omega_\iota$. The sum over $\iota$ of the coefficients of the
second term, before decay, is below $0.002591$. The bound $2\cdot10^6$ in the
proof of Lemma~\ref{lem:quadrature} remains valid for $\abs g\le2.5$, since
$2\sqrt3\cdot3\cdot2.5\cdot10^4<2\cdot10^6$.

The motion part is enclosed as in
Subsections~\ref{subsec:arcs}--\ref{subsec:adaptive}, with the factor
\eqref{eq:factor} replaced by $272\sqrt3A_e/(256\cdot2\pi\nsub^2)$.

Since $\fc_2+\fu(d)>0$, the third part requires a lower bound for $\cH_2$. For
$0\le x\le2$ let
\[
  \lens(x)=2\arccos\frac x2-\frac{x\sqrt{4-x^2}}2
\]
be the area of the intersection of two unit disks with centers at distance $x$,
and put $\lens(x)=0$ for $x>2$. By inclusion and exclusion and by unfolding one
of the two disks on the torus,
\begin{equation}\label{eq:H2lens}
  \frac{\cH_2(d)}{272}=2q-1+\frac1{2\sqrt3}\sum_{z\in\Lambda}
  \frac1{2\pi}\int_0^{2\pi}\lens\bigl(\abs{d(\cos\phi,\sin\phi)-z}\bigr)\dd\phi .
\end{equation}
All summands are nonnegative, so terms may be omitted. The function $\lens$ is
convex and decreasing. On an angular panel with midpoint $\phi_0$ and half-length
$\delta$, Jensen's inequality and the root mean square bound show that the mean
of the integrand for $\abs z=r$ is at least
\[
  \lens\Bigl(\sqrt{(d-r)^2+2dr\bigl(1-\cos\phi_0\,\tfrac{\sin\delta}\delta\bigr)}
  \Bigr).
\]
The square root is a convex function of $d$. Composing it with a supporting line
of $\lens$ gives a concave lower bound, which on a distance interval is at least
its endpoint chord. The endpoint values of the three parts are added and rounded
up to multiples of $10^{-8}$.

\subsection{Enclosing stars and anchors}\label{subsec:starsanchors}

The range $[0.0025,29.4]$ of side lengths is divided by a finite set of cuts into
consecutive closed intervals, which we call \emph{side intervals}. The cuts
include the $51$ knots of the stars, the endpoints of the base intervals of the
anchors, and the points $0.1$ and $0.2$ of \eqref{eq:paircorrections}. The initial
set of cuts is given in Subsection~\ref{subsec:exhaustion}, and later subdivisions
only add cuts. On a side interval every star function $f$ is therefore linear,
and each anchor is either active throughout or inactive throughout, up to the
right endpoint.

On a side interval the square of a linear function is convex and lies below its
chord. The diagonal part of \eqref{eq:startriangle} is added to the bound for
$\cY$ in this form, and the sum is maximized at the endpoints of the overlaps with
the radial intervals.

For the cross terms, fix two side intervals and collect the coefficients
$\varrho f(d_1)f(d_2)$ of all stars of the same order at the four pairs of
interval endpoints. For fixed endpoints this gives a trigonometric polynomial
$\sum_nb_n\cos(n\phi)$. On each of $8192$ equal intervals of $[0,\pi]$ it is at
most the larger endpoint value plus $\frac18(\pi/8192)^2\sum_nn^2\abs{b_n}$. At a
fixed angle the expression is bilinear in the two side lengths, so the four
bounds may be interpolated and maximized at the corners. The range of the angle
is found from the cosine law. The function $(x^2+y^2-z^2)/(2xy)$ is decreasing in
$z$, and in each of the variables $x$ and $y$ every stationary point is a
minimum. Its extrema on a box are therefore found among the corners and the edge
points with $y^2=x^2-z^2$ or $x^2=y^2-z^2$ at the lower endpoint of the other
variable.

The smoothed indicator $\widetilde\chi(p)$ equals one minus the sum over lattice
points of the area of the intersection of the unit disk about the lattice point
with the disk of radius $\ra$ about $p$, divided by $\pi\ra^2$. For partially
overlapping disks with centers at distance $r$ this area is
\[
  \ra^2\arccos\frac{r^2+\ra^2-1}{2r\ra}+\arccos\frac{r^2+1-\ra^2}{2r}
  -\tfrac12\sqrt{(1+\ra-r)(r+\ra-1)(r+1-\ra)(r+\ra+1)} .
\]
The verifier tabulates upper bounds for $\widetilde\chi$ on a grid of
$512\times512$ rectangles covering a period rectangle of $\Lambda$, using the
value at each center and the Lipschitz constant of Lemma~\ref{lem:anchor}. For
$\ra>0.6$ it also uses an enclosure of the gradient. Maxima over larger
rectangles are stored in a dyadic table and queried on enclosures of the four
positions \eqref{eq:anchorpositions}.

\subsection{Upper and lower gap lists}\label{subsec:gaps}

When the root and the distances vary over a box, the missed and the lost
directions of a partner are described by signed intervals of the circle whose
endpoints are affine functions of the box variables. The joint probabilities in
$\cH_3$ and $\cJ$ then become correlations of such intervals, which
Subsection~\ref{subsec:sweep} evaluates as the sums of ramp functions
\eqref{eq:ramps}.

It remains to bound $\cH_3$ from above and $\cJ$ from above, that is, to bound
joint losses from below. Fix the root and a distance, and measure directions as
fractions of a turn. Each disk that meets the circle of this radius about the
root covers an arc. On a box in the root and distance variables, the estimates
of Section~\ref{sec:enclosures} give for each arc an \emph{inner} arc contained in
it and an \emph{outer} arc containing it, whose endpoints are affine functions of
the box variables.

An \emph{oriented span} from $x$ to $x'$ is the indicator of $[x,x']$ if
$x\le x'$, and minus the indicator of $[x',x]$ otherwise, summed over all integer
translates. If $x\le x'$ the span is called \emph{forward}. Identities between
spans are understood up to finitely many endpoints. A formal inner arc may be
reversed at some points of a box, when the lower bound for its half-width is
negative there.

\begin{lemma}\label{lem:gaps}
\textup{(a)} Order the inner arcs of a packing cyclically in any fixed way, and
consider the oriented spans from the right end of each arc to the left end of the
next one, with one turn added at the end of the cycle. Their sum is at least the
indicator of the set of missed directions.

\textup{(b)} Let a family of oriented spans have the property that those which are
forward are disjoint and consist of missed directions. Then the sum of the
positive parts of the spans is at most the indicator of the set of missed
directions. The analogous statement holds for lost directions, if the spans are
gaps between outer arcs at contact, clipped to inner arcs of the initial packing.

\textup{(c)} Let $s_1$ and $s_2$ be values of oriented spans at two directions. If
at least one of the two spans is forward, then
$s_1s_2\le\max\{0,s_1\}\max\{0,s_2\}$.
\end{lemma}

\begin{proof}
In (a) the sum telescopes to one minus the sum of the oriented inner arcs. This
holds for any values of the endpoints, even if the order of the arcs changes
within the box. Forward inner arcs have disjoint interiors and lie in the set of
covered directions, and reversed ones contribute nonpositive terms. The sum of
the oriented inner arcs is therefore at most the indicator of the covered
directions. Part (b) is immediate. In (c) the factor belonging to the forward
span is nonnegative. If the other factor is negative, the left side is at most
zero and the right side is zero.
\end{proof}

For the lower lists, a gap begins after the right ends of all outer arcs that
precede it in the cycle and ends before the left ends of all that follow. The
required maxima and minima of affine functions are replaced by affine majorants
and minorants, obtained by shifting one of the functions by the largest possible
deviation from its competitors. The gaps that are forward are then disjoint from
the union of the outer arcs and from each other.

By part (a), the product of the sums of the upper lists of two partners majorizes
the indicator that both are missed. For $\cJ$ the coefficients $B_e$ and $C_e$ are
nonpositive, so a lower bound for the joint event is needed. By (b) and (c) it is
given by the products of lower spans of the two partners, provided that only those
products are kept in which at least one span is proved forward on the whole box.
All other products are replaced by zero. The upper lists are used only for
$\cH_3$ and the lower lists only for $\cJ$. No independence between the two
partners is assumed.

\subsection{The affine angular sweep}\label{subsec:sweep}

A cell is divided into rectangular \emph{tiles}. The convex function $w$ is
bounded above by its chord on the $y$-range of a tile. Since $0\le w''<1.6$ and
$w$ is decreasing, it is bounded below by the chord multiplied by the lower
density factor
\[
  \max\Bigl\{0,\ 1-\frac{0.8\,\delta_y^2}{w_+}\Bigr\},
\]
where $\delta_y$ is the half-length of the range and $w_+$ the value of $w$ at its
right end. For the tiles that end at $y=\frac12$ we have $w_+=w(\frac12)=0$, and
the quotient is undefined. The program therefore sets the lower density factor to
$0$ whenever the positivity of $w_+$ is not certified, so that no division by zero
occurs. This is a valid lower bound because $w\ge0$.

Let $\varsigma_1,\varsigma_2\in[-1,1]$ be the normalized coordinates of a tile in
$y$ and $s$. Under the normalized chord density they are independent,
$\varsigma_2$ is uniform, and $\varsigma_1$ has density
$\frac12(1+3\bar\varsigma_1\varsigma_1)$, where $\bar\varsigma_1$ is its mean and
$\abs{\bar\varsigma_1}\le\frac13$. Let $\varsigma_3,\varsigma_4\in[-1,1]$ be the
normalized deviations of the two distances. Arc endpoints are affine in
$\varsigma_1$, $\varsigma_2$ and the deviation of the corresponding distance. They
are stored as integers in units of $2^{-22}$ turn, and all errors are absorbed in
the constant term with the required direction of rounding.

For a real number $x$ write $(x)_+=\max\{0,x\}$. Let two oriented spans have
endpoints denoted by $x$ and $x'$, respectively. Put $\sg(x)=+1$ for the left
endpoint of a span and $\sg(x)=-1$ for the right endpoint. If the second span is
rotated by $\varphi$ turns, the integral of the product of the two spans over one
turn is
\begin{equation}\label{eq:ramps}
  -\sum_{x,x'}\sum_{n\in\ZZ}\sg(x)\sg(x')\,(x-x'+n-\varphi)_+ .
\end{equation}
This follows by writing each span as a signed sum of two step functions. For
fixed $\varphi$ only finitely many $n$ need to be considered, since for large $n$
all ramps are linear and the four terms cancel. By the definition of $\bx'$, the
quantities in \eqref{eq:H3J} are averages of \eqref{eq:ramps} over the two values
$\varphi=\pm\vartheta$, where the angle is measured in turns. For each tile the
function of $\varphi$ obtained by adding the two signs is therefore piecewise
linear in $\varphi$ and in the variables $\varsigma_j$. Between the points where a
ramp changes from zero to its linear branch, the sum over all spans is one affine
function. At these switches the following bound is used.

\begin{lemma}\label{lem:noise}
Let $c_1,c_2$ be real numbers and put
$H=\abs{c_1}(1+\abs{\bar\varsigma_1})+\abs{c_2}>0$. Then for all real $x$
\[
  \EE\bigl(x+c_1(\varsigma_1-\bar\varsigma_1)+c_2\varsigma_2\bigr)_+
  \le (x)_++\frac{\bigl((H-\abs x)_+\bigr)^2}{4H}.
\]
\end{lemma}

\begin{proof}
Compare the law of $\varsigma_1-\bar\varsigma_1$ with the uniform law on
$[-1-\abs{\bar\varsigma_1},1+\abs{\bar\varsigma_1}]$. The difference of the
densities, the first minus the second, has the successive signs $-,+,-$, where
some of the ranges may be empty. Both laws have mass one and mean zero. Given a
convex function, subtract the affine function that agrees with it at the two sign
changes. The integral of the result against the difference of the densities is
nonpositive. Hence the first law gives a smaller expectation to every convex
function. For the sum of two independent centered uniform variables with
half-widths $H_1$ and $H_2$, convexity with weights $H_1/(H_1+H_2)$ and
$H_2/(H_1+H_2)$ bounds the expectation of a convex function by that for one
uniform variable of half-width $H_1+H_2$. For a uniform variable on $[-H,H]$ the
expectation of the positive part is the right side of the claim.
\end{proof}

The angle range $[0,\pi]$ is divided into equal bins. For every tile and every
pair of spans, the ramps in \eqref{eq:ramps} are replaced by their nominal
branches, chosen at the midpoint of the tile. A ramp with negative total
coefficient is bounded above by either branch, since $(x)_+\ge x$ and
$(x)_+\ge0$. For a ramp with positive total coefficient the error of the nominal
branch is bounded by Lemma~\ref{lem:noise} in the bins near the switch and is
zero elsewhere. All contributions, including the coefficients of $\varsigma_3$
and $\varsigma_4$, are added in exact integer arithmetic. Only after this
summation are the two distance coefficients replaced by their absolute values, so
that cancellation between different spans and tiles is retained. The remaining
affine function of the angle is maximized at the ends of each bin. The result is
an upper bound for $\cH_3$, or for $\cJ$, on the product of two side intervals and
an angular bin.

Before these refined bounds are computed, a coarse upper bound for $\cH_3$ is
tabulated for all pairs of side intervals. It uses $32\times8$ tiles of the
sector, a subdivision of the turn into $2^{20}$ parts and $2048$ angular bins, and
only arcs that are covered from every point of the tile. Missing or discarded
entries of any table count as no information, for $\cJ$ as the bound zero.

\subsection{Exhaustion of the side domain}\label{subsec:exhaustion}

Side lengths are integers in units of $10^{-6}$. The base mesh has the cut points
$2{,}500$ and $25{,}000\,n$ for $1\le n\le1{,}176$. It runs from $2{,}500$ to
$29{,}400{,}000$ and has $1{,}176$ intervals. The cuts $0.1$ and $0.2$ of
\eqref{eq:paircorrections} already belong to it. Among the star knots and the
endpoints of the anchor intervals there are $23$ further points that do not lie on
this grid, and each of them splits one interval into two. The initial mesh
therefore has $1{,}176+23=1{,}199$ side intervals.

After sorting, a triangle lies in a product of three side intervals with indices
in nondecreasing order. If the lower endpoint of the third interval exceeds the
sum of the upper endpoints of the first two, the product contains no triangle.
This test is exact in integers. Products satisfying it with equality are retained,
so that degenerate triangles are included. At a discontinuity of the coefficients,
the bounds on each side are tested on the closed box with the coefficients of that
side.

For each remaining product the verifier adds the upper bounds for $\cY$ and the
diagonal star terms at the three sides, the cross star terms at the three
vertices, the anchor terms, the smallest of the available upper bounds for
$\cH_3$, and for each vertex the bound for $\cJ$ or zero. A product is removed only
if the sum, rounded upward, is strictly negative. The range of an angle may be
subdivided, in which case all parts must succeed. The surviving products are
subdivided by bisecting side intervals, and all children that pass the ordering
and triangle tests are examined again. Bounds computed for a parent remain valid
for its children. By induction, every triangle in the domain lies in a removed
product or in a product that is still on the list. The computation succeeds only
when the list is empty.

As an additional check, the verifier computes the exact volumes of the removed
and remaining sets of triples, in units of $10^{-18}/12$, and tests that the total
is conserved at every subdivision. In these units the ordered domain has volume
\[
  2(29{,}400{,}000-2{,}500)^3-(29{,}400{,}000-5{,}000)^3
  =25412182897593750000000 .
\]

The outcome is given in Table~\ref{tab:outcome17}. In the last of the eight
rounds, $1{,}825$ products were subdivided into $11{,}048$ candidates, of which
the inherited bounds left $3{,}151$. An angular table with $8\times4$ tiles per
cell and $8{,}192$ bins, computed for the $1{,}839$ pairs of incident side
intervals that occur, removed all of them. The final residual volume is
$0/25412182897593750000000$, and the list is empty, with $0$ failed and $0$
remaining products. This proves Proposition~\ref{prop:certificate17} under the
arithmetic assumptions of Subsection~\ref{subsec:arithmetic}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Count inequalities (cells $\times$ miss counts $\times$ distance ranges) & $9{,}984$\\
Smallest surplus, in units of $10^{-9}$ & $262{,}683$\\
Count inequalities violated & $0$\\
Radial intervals & $9{,}691$\\
Initial side intervals & $1{,}199$\\
Initial products of side intervals & $139{,}089{,}460$\\
Rounds of subdivision & $8$\\
Final side intervals & $11{,}086$\\
Terminal products & $150{,}507{,}622$\\
Box checks, including reevaluations & $160{,}437{,}660$\\
Failed products & $0$\\
Remaining products & $0$\\
\bottomrule
\end{tabular}
\caption{Results of the verification of $\cF<0$ for seventeen sites.}
\label{tab:outcome17}
\end{table}

\subsection{Programs, data and reproduction}\label{subsec:reproduction}

All programs and data are available at
\begin{center}
\url{https://github.com/Radioheading/unit-disk-cover},
\end{center}
which is not to be confused with the repository of the same name cited
as~\cite{Malkemus}. The verifiers are written in C++17 and use no external
numerical libraries.

\paragraph{Sixteen sites.}
The directory \texttt{verifier} contains the programs \texttt{radial.cpp}, which
encloses $\cR$, and \texttt{cover.cpp}, which encloses $\cD$ and compares the sum
with the target. With their four headers they have $816$ lines. The only
certificate data are two files of integers. The file \texttt{weights.txt} has
$1{,}821$ entries. It contains, in this order, the constant $b$, the coefficients
$\gamma_j$, the values of $g$, the values of $\zeta$, the weights $\alpha_j$, the
weights $\beta_j$, and finally the number of plane waves followed by pairs
consisting of a frequency index and a weight. A frequency is its index divided by
$20$, and all entries other than the count and the frequency indices are in units
of $10^{-9}$. The file \texttt{motions.txt} has $8{,}647$ entries. It contains the
number of velocity fields, then for each field the $49$ values of $u^+$ followed
by the $49$ values of $u^-$, in units of $1/720$, and then for each cell its fields
with their weights $\rho_e$, in units of $10^{-9}$. An auxiliary script tests the
bounds by independent numerical methods. It enumerates all $84{,}228$ nonzero wave
vectors with $\abs k\le176\pi$, applies a different integration rule, and
evaluates angular losses at $60$ distances, including $d=60$.

\paragraph{Seventeen sites.}
The directory \texttt{seventeen} contains five translation units and seven
headers, with $3{,}416$ lines in total, six text files of input data and one
build script. The program \texttt{cap.cpp} proves Lemma~\ref{lem:cap}. The
programs \texttt{spectrum16.cpp} and \texttt{repair16.cpp} carry out the
computation for sixteen sites again, and when compiled with the option
\texttt{-DMARKED} they prove \eqref{eq:mixedcertificate}. The program
\texttt{radial17.cpp} computes the radial envelopes of
Subsection~\ref{subsec:radial17} and the eight bounds \eqref{eq:projection}, and
\texttt{scan.cpp} carries out the exhaustion of
Subsection~\ref{subsec:exhaustion}. The count inequalities of
Proposition~\ref{prop:pose} are checked in both of the last two programs. The
inputs are \texttt{cap.txt} (the weights $\tw_j$), \texttt{weights.txt} and
\texttt{motions.txt} as above, \texttt{moves.txt} (the velocity fields for
seventeen sites, of which $110$ are active), \texttt{cert.txt} (the operator
certificates, lists, count constants, stars and anchors) and \texttt{recipe.txt}
(further stars and anchors, and the schedule of refinements).

The stars and anchors come from two families, which are combined with the convex
weights $\frac14$ and $\frac34$. The file \texttt{cert.txt} supplies $45$ anchors
and $333$ stars, and \texttt{recipe.txt} supplies $3$ further anchors and $300$
further stars. In total there are $45+3=48$ anchors and $333+300=633$ stars. The
knots are nested: those of the second family refine those of the first, so that
all star functions are piecewise linear with respect to the common set of $51$
knots. The schedule influences only the computing time and the choice of valid
bounds.

The complete verification is run by \texttt{bash verify.sh}, and the audit build
by \texttt{bash verify.sh audit}. The latter uses \texttt{std::nextafter}, the
undefined behavior and floating-point conversion sanitizers without recovery, and
the assertions of the standard library. Each run starts from the six input files
in a fresh directory. Success requires exit status zero and the final message
\texttt{0 failed, 0 remaining}. The audited archive has the SHA-256 digest
\begin{center}
\footnotesize
\texttt{ec1af2f537c7cdb7de5464c07fc0454b}\\
\texttt{8bd8b67d6f7ad57a19f6dc729223c600}
\end{center}
and the published directory agrees with it byte for byte.

\paragraph{Lean.}
The proof of Theorem~\ref{thm:sixteen} described in
Subsection~\ref{subsec:lean} is checked by the two commands
\begin{quote}
\small
\begin{verbatim}
lake build UncondCore Uncond Sixteen
lake env lean --stdin < UncondSixteen.lean
\end{verbatim}
\end{quote}
The first command performs the check. The second reads the compiled result and
prints the axioms.

\subsection{Audits and internal review}\label{subsec:audit}

The verification for seventeen sites was examined in five ways, summarized in
Table~\ref{tab:audit}. The first two are complete runs of the verification on two
processor architectures, each in the normal and in the audit build. All four runs
gave the same counts and the same residual volume. On AArch64 the radial tables
and the coarse angular table, a file of $708{,}685{,}824$ bytes, were compared and
agree byte for byte between the two builds. No sanitizer or assertion reported an
error. The third and fourth audits are internal adversarial review by separate
model instances that did not write the verifier.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}
>{\raggedright\arraybackslash}p{0.17\textwidth}
>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\toprule
Audit & Time & Result\\
\midrule
1. Linux AArch64, normal build & 25 min 45 s &
$160{,}437{,}660$ checks, $150{,}507{,}622$ terminal products, $0$ failed, $0$
remaining\\
\phantom{1. }Linux AArch64, audit build & 61 min 05 s & identical counts, no
diagnostics\\
\addlinespace
2. Linux x86\_64, normal build & 21 min 53 s & identical counts\\
\phantom{2. }Linux x86\_64, audit build & 48 min 49 s & identical counts, no
diagnostics\\
\addlinespace
3. Claude Opus 5.6 & --- & internal adversarial review of the written proof, the
build script and all twelve source files; no error found\\
\addlinespace
4. Claude Fable 5.2 & --- & internal adversarial review in two parts, covering the
written proof and one-distance bounds, and the angular sweep, gap lists and
exhaustion; no breaking error found\\
\addlinespace
5. Python cross-check & --- & separate script reading the certificate data; all
tests passed\\
\bottomrule
\end{tabular}
\caption{Audits of the verification for seventeen sites. All compiled runs used
GCC~13.3.0.}
\label{tab:audit}
\end{table}

The Python script of the fifth audit does not share code with the verifier. It
confirms the star identity of Lemma~\ref{lem:star} by direct summation, with a
discrepancy of $1.42\cdot10^{-16}$, and a clearance of at least $0.001555$ for the
two points of each of the $48$ anchors. It tests the monotonicity
\eqref{eq:monotone} of all $110$ active velocity fields, on the range of
Lemma~\ref{lem:packing}. It also evaluates the $9{,}984$ count inequalities and
finds no violation and a smallest surplus of $262{,}701$ units. The verifier's
value $262{,}683$ is slightly smaller, as one expects from its separate downward
rounding of every term. Finally, for actual sets of seventeen points and
$50{,}000$ random poses, the script compares sums over poses with their
decomposition into triangles and finds agreement to $1.11\cdot10^{-16}$.

The two reviews recorded observations on robustness that do not affect the
result. The scanning program uses the value zero for the corrections
\eqref{eq:paircorrections} in the range $0.1\le d<0.2$, in agreement with the data
file, without reading it from that file. The bound for the origin velocity of the
fields for seventeen sites is $\sqrt3/3$ rather than $\sqrt3/4$, which is the form
used in Lemma~\ref{lem:contact}. The assertions in the programs are part of the
verification and must not be disabled. The systems that carried out the third and
fourth audits are also authors of this paper. The reviews and the Python script
serve as evidence for the correctness of the text and the programs and are not
used in the proof.

\subsection{Lean formalization}\label{subsec:lean}

There are three Lean~4 files (version 4.37.1, with Mathlib). The file
\texttt{Sixteen.lean} contains the reduction for sixteen sites, conditional on
three numerical hypotheses. The file \texttt{UncondSixteen.lean} removes these
hypotheses and proves Theorem~\ref{thm:sixteen}. The file \texttt{Seventeen.lean}
contains the reduction for seventeen sites, conditional on seven numerical
hypotheses.

\paragraph{The conditional reduction for sixteen sites.}
The theorem proved in \texttt{Sixteen.lean} is the following.
\begin{quote}
\small\ttfamily
theorem sixteen\_coverable\\
\hspace*{1.5em}(H\_ell : $\forall$ k, 0 < Sixteen.ell Sixteen.P Sixteen.Q k)\\
\hspace*{1.5em}(H\_omega : $\forall$ c, 0 < Sixteen.wc c)\\
\hspace*{1.5em}(H\_cert : $\forall$ d $\in$ Set.Icc (0 : $\mathbb R$) 60,\\
\hspace*{4.5em}Sixteen.D d + Sixteen.R d < -3/64) :\\
\hspace*{1.5em}DiskCover.Universal 16
\end{quote}
The conclusion is the formal counterpart of Theorem~\ref{thm:sixteen}. The three
hypotheses, which are not proved in this file, are
\begin{enumerate}
\item[(i)] \texttt{H\_ell}: $\ell_k>0$ for every wave vector $k$;
\item[(ii)] \texttt{H\_omega}: $\omega>0$ on each of the $256$ cells;
\item[(iii)] \texttt{H\_cert}: $\cD(d)+\cR(d)<-3/64$ for all $d\in[0,60]$, which
is Proposition~\ref{prop:certificate}.
\end{enumerate}
Proved without further hypotheses are the reduction to diameter at most $60$, the
bound $M\le13$ from four half-period translations, the completion of the square
for $\cL=I-\cP+2\cQ$, the Fourier and Bessel identities and the formula for the
terms above $176\pi$, the repair argument, and the reduction to the radial
inequality. All integers of the two data files are embedded in the formalization,
and the packing condition for all $80$ velocity fields is proved by kernel
reduction. The file has $3{,}540$ lines and contains no \texttt{sorry}. It depends
only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\paragraph{The proof without numerical hypotheses.}
The file \texttt{UncondSixteen.lean} proves
\begin{quote}
\small\ttfamily
theorem sixteen\_coverable\_unconditional :\\
\hspace*{1.5em}DiskCover.Universal 16
\end{quote}
It has no hypotheses and contains no \texttt{sorry}. Hypotheses (i) and (ii) are
discharged by the theorems \texttt{Sixteen.ell\_pos} and
\texttt{Sixteen.omega\_pos}, whose computations are checked by the Lean kernel.
For (iii), a checking function \texttt{Cert.certOK} is defined in Lean, and the
theorem \texttt{Cert.certOK\_sound} states that if this function returns
\texttt{true}, then \texttt{H\_cert} holds, with the same constant $-3/64$ and the
same interval $[0,60]$. A single use of \texttt{native\_decide} evaluates the
function on the certificate. Thus the inequality \eqref{eq:certificate} itself,
and not only Theorem~\ref{thm:sixteen}, is available in Lean.

The checker computes with integers in units of $2^{-48}$, each accompanied by an
error bound. It divides $[0,60]$ into $3{,}200$ consecutive intervals of variable
length. On each interval it bounds $\cD$ from above by an adaptive subdivision of
the $256$ cells, and it bounds $\cR$ from above by its values at the two ends, a
bound for the second derivative, and the contribution of the terms above $176\pi$.
For $0\le d\le1/1024$, which includes the case $d=0$ of repeated sites, the
geometric computation is replaced by the separately proved bound $\cD\le4$. The
table of intervals was found by a search, but it serves only as a hint. Every
interval is checked by \texttt{Cert.certOK}, and a wrong entry can only make the
check fail. The number of intervals differs from the $11{,}461$ distance intervals
of Table~\ref{tab:outcome} because the two programs use different enclosures and
choose the interval lengths differently. Floating-point numbers are used only to
guess cut points and angles, and \texttt{Cert.certOK\_sound} is proved for
arbitrary values of these guesses.

The output of \texttt{\#print axioms} for the four theorems is
\begin{quote}
\footnotesize
\begin{verbatim}
'Sixteen.omega_pos' depends on axioms: [propext, Classical.choice, Quot.sound]
'Sixteen.ell_pos' depends on axioms: [propext, Classical.choice, Quot.sound]
'Cert.certOK_sound' depends on axioms: [propext, Classical.choice, Quot.sound]
'sixteen_coverable_unconditional' depends on axioms: [propext,
 Classical.choice,
 Quot.sound,
 Cert.cert_ok._native.native_decide.ax_1_1]
\end{verbatim}
\end{quote}
The last axiom is introduced by \texttt{native\_decide}. It states that
\begin{quote}
\footnotesize
\begin{verbatim}
decide (Cert.certOK Cert.coefHex Cert.nodesN = true) = true
\end{verbatim}
\end{quote}
that is, that the compiled checker returned \texttt{true}. No external verifier
program is used. In addition to the kernel and the three standard axioms, this
proof of Theorem~\ref{thm:sixteen} trusts the Lean~4 compiler and runtime,
including its arithmetic for large integers. The evaluation took $393$ minutes of
processor time, or $3$ minutes and $20$ seconds on a machine with $256$ threads.
We have not attempted to carry it out inside the kernel.

The proof of Proposition~\ref{prop:certificate} in Section~\ref{sec:enclosures}
and the one in \texttt{UncondSixteen.lean} use the same certificate data, but
different enclosures and different programs.

\paragraph{The conditional reduction for seventeen sites.}
The reduction behind Theorem~\ref{thm:main} is formalized in
\texttt{Seventeen.lean}. The file has $7{,}795$ lines, contains neither
\texttt{sorry} nor \texttt{native\_decide}, and depends only on the three standard
axioms. The following are proved there without further hypotheses:
\begin{itemize}
\item the reduction to side lengths in $[1/400,147/5]^3$;
\item the packing condition for all $110$ active velocity fields, given by
$110\cdot98=10{,}780$ integers;
\item the weight conditions on all $256$ cells, the $9{,}984$ count inequalities
of Proposition~\ref{prop:pose}, and the clearance of all $48$ anchors;
\item the completion of the square for the two operators, the star identity of
Lemma~\ref{lem:star}, and the nonnegativity statement of Lemma~\ref{lem:anchor}.
\end{itemize}
The statement for sixteen points is deduced there from the covering statement with
one marked site of Subsection~\ref{subsec:marked}. This is possible because a
marked site is covered only at distance less than $R<1$ from a center, so that a
cover in the marked sense is also a cover in the ordinary sense.

The seven hypotheses of the theorem in \texttt{Seventeen.lean} are listed in
Table~\ref{tab:hypotheses}, together with the corresponding statements of this
paper. They are established outside Lean by the C++17 verifier.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}
>{\raggedright\arraybackslash}p{0.45\textwidth}
>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Hypothesis & Content & Statement in this paper\\
\midrule
\texttt{H\_marked\_tile} & weighted miss cap for sixteen sites, one of them marked
& Lemma~\ref{lem:cap}(b)\\
\addlinespace
\texttt{H\_marked\_ell} & $\ell_k>0$ for the operator of the sixteen-site
certificate, as used with a marked site & hypothesis of
Proposition~\ref{prop:square}, used for \eqref{eq:mixed}\\
\addlinespace
\texttt{H\_marked\_radial} & radial inequalities for ordinary pairs and for pairs
containing the marked site & \eqref{eq:certificate} and
\eqref{eq:mixedcertificate}, used for Proposition~\ref{prop:closepair}\\
\addlinespace
\texttt{H\_projection} & the eight bounds for $k=2,\dots,9$ &
\eqref{eq:projection}, used for Proposition~\ref{prop:largediameter}\\
\addlinespace
\texttt{H\_tile} & weighted miss cap for seventeen sites &
Lemma~\ref{lem:cap}(a)\\
\addlinespace
\texttt{H\_ell} & $\ell_k>0$ for the two operators $\iota=1,2$ & hypothesis of
Proposition~\ref{prop:square}, used for \eqref{eq:Obound}\\
\addlinespace
\texttt{H\_phi\_neg} & $\cF<0$ for all triangles with sides in $[1/400,147/5]$ &
Proposition~\ref{prop:certificate17}\\
\bottomrule
\end{tabular}
\caption{The seven numerical hypotheses of \texttt{Seventeen.lean}.}
\label{tab:hypotheses}
\end{table}

The results of \texttt{UncondSixteen.lean} concern sixteen ordinary sites. They
include neither the inequality \eqref{eq:mixedcertificate} for a marked site nor
Proposition~\ref{prop:certificate17}. In Lean, Theorem~\ref{thm:main} therefore
remains conditional on numerical hypotheses, and its proof in this paper relies on
the C++17 verifier.

\section{Acknowledgments and research workflow}\label{sec:workflow}

The results of this paper were obtained in a collaboration between two human
authors and four AI systems. The systems worked in parallel on separate
approaches, their proposals were criticized by the other systems, and a claim was
accepted only after its verifier had run to completion. The work was divided as
follows.
\begin{itemize}
\item \emph{Xingyang Li and Kunpeng Wang} chose the problem, directed the
research, and built the computing and verification infrastructure. They monitored
the progress of the systems, identified unproductive directions, decided when to
change strategy, and supervised the runs on both processor architectures.
\item \emph{GPT-6.3 Astra} (OpenAI) discovered the proof for sixteen points based
on pair distances alone, including the completion of the square for
$\cL=I-\cP+2\cQ$ and the $80$ velocity fields. It wrote the conditional Lean~4
formalizations for sixteen and seventeen points (\texttt{Sixteen.lean} and
\texttt{Seventeen.lean}) and engineered the C++17 verifiers, including the final
program archive for seventeen points.
\item \emph{Gemini 4 Neon} (Google) devised the three-dimensional approach for
seventeen points, namely the sign-definite condition on the joint motion terms and
the combination of star squares and anchors in a triangle inequality.
\item \emph{Claude Opus 5.6} (Anthropic) carried out the first internal
adversarial review of the proof for seventeen points and of its source code,
reviewed the proof for sixteen points, and drafted the manuscript.
\item \emph{Claude Fable 5.2} (Anthropic) carried out the second internal
adversarial review, reviewed the proof for sixteen points, and reviewed the
manuscript.
\end{itemize}
Both internal reviews were made by separate model instances that did not write the
verifier. The Lean~4 proof of Theorem~\ref{thm:sixteen} without numerical
hypotheses (\texttt{UncondSixteen.lean}) builds on \texttt{Sixteen.lean} and
replaces the external verifier for sixteen points by a checker whose soundness is
proved in Lean.

We are indebted to the earlier work on this problem cited in the introduction, in
particular to Erik Malkemus, whose $38$-point obstruction provides the upper bound
in Remark~\ref{rem:upper}.

\end{document}